%% file: main.tex
\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,top=27mm,bottom=28mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.89]{helvet}
\usepackage{amsmath,amssymb,amsthm,microtype,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{172932}
\definecolor{pine}{HTML}{016C60}
\definecolor{slate}{HTML}{46606E}
\hypersetup{pdftitle={Exact cubic phase concentration in prime dimension},
 pdfauthor={Mack Grenfell},pdfsubject={Stabilizer protocols for unknown pure states},
 linkcolor=pine,citecolor=pine,urlcolor=pine}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{pine}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\im}{\operatorname{im}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Stab}{\operatorname{Stab}}

\begin{document}
\color{ink}
\thispagestyle{plain}
\begingroup
\setlength{\parindent}{0pt}
\renewcommand{\sfdefault}{lmss}
{\fontsize{23}{27}\selectfont\bfseries\color[HTML]{182B36} Exact cubic phase concentration\\ in prime dimension\par}
\vspace{5pt}
{\color[HTML]{05665E}\large A uniform success bound and the number of copies required\par}
\vspace{6pt}
{\sffamily\color[HTML]{182B36}Mack Grenfell\hfill{\color[HTML]{42616C}\small 16 December 2026}\par}
\endgroup\vspace{10pt}
\noindent
\begingroup\small\color[HTML]{182B36}\textbf{Abstract.}
In prime dimension $p\ge5$, a fixed stabilizer protocol extracts
a prescribed cubic phase state from $p$ identical copies of an unknown
pure nonstabilizer on $n$ sites. Success is at least a positive
$p$-dependent multiple of the infidelity to the nearest stabilizer.
On Haar-random blocks the success probability concentrates near
$p^{-(p-3)/2}$ with variance $O_p(p^{-5n})$. With probability
tending to one it lies below this limit at five and above it at every
larger fixed prime. With fewer copies,
exactness forces at least quadratic decay near stabilizers and mean
success $O_p(p^{-n})$. At $5,7,11$ it forces zero success on every
identical pure input. The proof at eleven uses a finite computation.
The construction uses a cyclic permutation and a $p$-adic argument
that separates the three cube classes when $p\equiv1\bmod3$.\par\endgroup

\section{The concentration problem}
Fix a prime $p\ge5$, put $F=\mathbb F_p$, $\omega=\exp(2\pi i/p)$
and choose $\kappa\in F^\times$ in advance. Each input block is a
unit vector $\psi$ in $(\mathbb C^p)^{\otimes n}$ for some $n\ge1$,
with arbitrary entanglement within the block. Write
\[
 |C_\kappa\rangle=\frac1{\sqrt p}\sum_{t\in F}\omega^{\kappa t^3}|t\rangle,
 \quad F_{\rm stab}(\psi)=\max_{\phi\in\Stab_n}|\langle\phi,\psi\rangle|^2,
 \quad \delta=1-F_{\rm stab}(\psi),
\]
where $\Stab_n$ denotes the pure stabilizer states of the whole block.
A fixed protocol knows $p,n,\kappa$ and has no description of $\psi$.
It may use stabilizer ancillas or their mixtures, Clifford gates,
Pauli measurements, classical randomness, feedforward and discards.
Success is flagged in finite time, with no uniform depth bound.
Exactness means that whenever success has positive probability,
the corrected output conditioned on success is the prescribed pure
state, including the average over records and randomness.

\begin{theorem}\label{thm:main}
For each $p$ there is an explicit $c_p>0$ such that for every
$n,\kappa$ a fixed protocol on $\psi^{\otimes p}$ returns the ray
of $|C_\kappa\rangle$ on each nonzero success record. It rejects
stabilizers and uses $O(p^2 n)$ one- and two-site Clifford gates
and at most $pn$ Pauli readings. Its success probability $Q_n$
and that of \emph{any} exact protocol on $k<p$ copies satisfy
\[
   Q_n(\psi)\ge c_p\delta,\qquad
   \Pr(\text{success on $k$ copies})\le \binom{k}{2}\delta^2 .
\]
\end{theorem}

\noindent
Thus fewer copies cannot give a linear guarantee even at a fixed
$n$. Appendix~\ref{sec:constant} gives a very small admissible
constant. Optimal success probabilities at $p$ copies are a
separate question.

\paragraph{Where the cubic comes from.}
A cycle fixes a tensor power. After commuting Pauli readouts,
the same cycle can act on one surviving coordinate as a shift
with a quadratic phase. The invariance equation then prescribes
the first difference of the output exponent. Its discrete integral
is cubic. The difficulty is to prove that the desired quadratic
coefficient occurs with enough probability on every nonstabilizer.

\newpage
\paragraph{Three probability requirements.}
At fixed $n$ let $k_{\rm pos}(p,n,\kappa)$ be the least number of
copies giving positive success on every pure nonstabilizer under
exactness. For every $\kappa$, Theorem~\ref{thm:finite} gives
\[
 k_{\rm pos}(p,n,\kappa)=p\quad(p=5,7,11),\qquad
           11\le k_{\rm pos}(13,n,\kappa)\le13 .
\]
If $k<p$ suffices, Proposition~\ref{prop:binary} gives
$p\le5\cdot2^{k-7}$ and $k\ge C\log_2 p$ with $C\approx1.294$.
The exact threshold above eleven remains open here.

A positive floor independent of $n$ under the promise $\delta\ge b$
for fixed $0<b<1$ requires exactly $p$ copies. At $p$ copies,
$Q_n$ concentrates near $1/B$ on Haar-random blocks, with variance
$O_p(p^{-5n})$ for $B=p^{(p-3)/2}$ (Theorem~\ref{thm:bias}).
With $k<p$, exact protocols have Haar mean success $O_{p,k}(p^{-n})$.
At $k<p$ a uniform floor is impossible even for outputs beating the
best stabilizer fidelity by a fixed margin (Theorem~\ref{thm:haar}).
The third requirement is the linear guarantee down to $\delta=0$
in Theorem~\ref{thm:main}.

\paragraph{Relation to earlier work.}
Rizzo and Leone \cite[Theorem 5 and Discussion]{rizzo} concentrated
six copies of an unknown pure nonstabilizer qubit to a CCZ state and posed the
qudit question. Clarke \cite[Theorem 1, Lemma 9 and Corollary 13]{clarke}
treats six copies and a Norrell target for qutrit blocks.
The eight-copy construction of \cite[Theorem 1]{eight} gives a linear
guarantee for multiqubit inputs. Reed--Muller distillation
\cite[Theorem 2]{cab} can suppress error near a designated input
using $p-1$ copies. Here each success must give the exact target
for every unknown pure input.

We use stochastic orthogonal actions in the Clifford commutant
\cite[Definition 4.11 and Lemmas 4.5, 4.13]{gnw}. Commutation holds
for all $n$. The stabilizer test of Gross, Nezami and Walter
\cite[Theorem 3.11]{gnw} concerns detection.

\paragraph{Why the prescribed phase matters.}
Rescaling the Alltop vector changes $\kappa$ by a cube
\cite[Eq.~(30)]{alltop}. Cubing is bijective at eleven, but its nonzero
image at thirteen is $\{1,5,8,12\}$. Rescaling one coefficient there
misses two classes. The decoder gives cubic word equations for
each prescribed coefficient. Li's cyclotomic method for the finite
parabola \cite[Lemmas 3.3--3.4, Eqs.~(17)--(19)]{li} gives an affine
first term and degree bounds on later terms. Section~\ref{sec:rigidity}
derives estimates for arbitrary amplitudes over a valued field and rules
out cancellation at one frequency for $p\equiv1\bmod3$.

\paragraph{The common five-level case.}
The companion \cite{five} has the same pooled success effect at five.
For the differentiation matrix of Section~\ref{sec:decoder},
differentiating $1-(X-j)^4$ three times gives $(N^3)_{ij}=i-j$.
Since $N^6=0$, the matrix in \eqref{eq:effect} is $I+\lambda N^3$.
At $\lambda=1$ the permutation $U$ sends $x_i$ to
$x_i+i\sum_jx_j-\sum_j j x_j$. In Newton coordinates
$x_i=u+iv+\binom i2 z+\binom i3 r+\binom i4 w$ this translates
$(u,v)$ by $(r+w,w)$, fixing the other entries.
Apply the positive Fourier gate $|u\rangle\mapsto
5^{-n/2}\sum_a\omega^{a\cdot u}|a\rangle$ to each of $u,v$.
At readouts $a,b$ the conjugated shear has eigenvalue $\omega^h$
for the companion's score $h=a\cdot(r+w)+b\cdot w$.

Our projector $P_c$ selects $h=-c/2$ with $c=6\kappa$,
so $\kappa=-2h$ in this field. Thus
$\sum_{c\ne0}P_c=I-\tfrac15\sum_{\lambda\in F}U^\lambda$
accepts exactly $h\ne0$, possibly with different fine records.
Each sector contributes a quarter on identical copies
(Section~\ref{sec:ranktwo}). The companion proves the pooled bound
$\tfrac9{20}\delta$ by hand, reports a Lean proof of $\tfrac25\delta$
and proves one-site optimality \cite[Theorems A and C]{five}.
Our general proof uses none of these results.

\input{decoder}
\input{rigidity}
\input{probability}
\input{lower}
\input{finite}
\input{haar}
\appendix
\input{constant}

\newpage
\section{Verification and a worked example}\label{sec:verification}
Theorem~\ref{thm:main} is proved by hand. Given the coefficient
estimates of Section~\ref{sec:rigidity}, the Lean theorem
\texttt{Slope.first\_isolation} isolates the all-ones term before
taking logarithms. Then \texttt{Cubic.raw\_isolation} checks
factorial costs through integer quotients and reduces both
exponents. Either a least linear term is isolated or only the
stated square can have nonpositive valuation at character $m$.
The analytic inputs, circuit and full theorem are outside these
formal checks.

The ten-copy obstruction in Theorem~\ref{thm:finite} uses the
exhaustive C++ calculation of Section~\ref{sec:search}. All
other program results below are checks or examples. In particular
the binary tests are exact reductions of \eqref{eq:words} on
nonzero binary amplitude vectors. They do not determine the zero
set over $\mathbb C$.

\begin{center}
\small
\begin{tabular}{@{}lrrrl@{}}
\toprule
Prime $p$ & $B$ & Class size & Binary vectors tested & $k_{\rm pos}(p,n,\kappa)$\\
\midrule
5 & 5 & 4 & 31 & 5\\
7 & 49 & 2 & 127 & 7\\
11 & 14\,641 & 10 & 2\,047 & 11\\
13 & 371\,293 & 4 & 8\,191 & 11 to 13\\
\bottomrule
\end{tabular}
\end{center}
\noindent
Here $B$ is the denominator in \eqref{eq:effect} and the class
size counts coefficients reachable by rescaling. At thirteen,
the nonzero classes have representatives $1,2,4$.

\paragraph{Checking the Haar coefficients.}
For $p=5,7$ the following loops check Section~\ref{sec:ranktwo}.
Use elimination over $F$, with $P_\sigma e_i=e_{\sigma(i)}$
and $N_{ij}=(i-j)^{p-2}$.
\begin{quote}\small
Initialize $b_0,\ldots,b_{p-1}$ to zero.\\
For each nonzero tuple $\lambda\in F^{\{3,5,\ldots,p-2\}}$\\
\hspace*{1em}Set $E=\sum_j\lambda_j N^j$ and $G=I+E+E^2/2$.\\
\hspace*{1em}For each permutation $\sigma$ of $0,\ldots,p-1$\\
\hspace*{2em}If $\operatorname{rank}(G-P_\sigma)=2$, increment $b_{\lambda_3}$.
\end{quote}
The short formula for $G$ is valid here because $E^3=0$ at five and
seven. The $4\cdot5!$ pairs at five give $(0,11,11,11,11)$.
The $48\cdot7!$ pairs at seven give $(6,0,0,0,0,0,0)$.
The identity tuple is absent because it contributes exactly one
to $B Q_n$. The program \texttt{checks/haar\_bias.py} performs this
check. Theorem~\ref{thm:bias} uses the hand count alone.

\paragraph{A worked example at eleven.}

Run \texttt{python3 checks/instrument.py -{}-trace-11}. On eleven copies of $(|0\rangle+|1\rangle)/\sqrt2$,
the recorded exponents $(0,0,0,0,0,0,0,3,1,9)$ in the controller's
order give corrected output exponents
$(2,3,10,7,0,6,9,4,8,5,1)$, equal to $2+t^3\bmod 11$.
This ten-reading prefix has probability $1/(2^{11}11^8)$.
The example transfers the output by two further Bell readings,
for twelve in all. Each of their $11^2$ outcome pairs has conditional
probability $1/11^2$. The $pn$ bound in Theorem~\ref{thm:main} uses
direct decoding as in Section~\ref{sec:stream}.
Counting binary word pairs with their character weights
in \eqref{eq:effect}, \texttt{binary.py} gives total success
$(2090-132)/(2^{11}11^4)=89/1\,362\,944$ for this input and any
one prescribed nonzero coefficient. The count groups ordered binary
words $x,y=G_\lambda x$ by $3\lambda_3$. Constant words cancel.
There are $2090$ remaining pairs at zero and $132$ at each nonzero
value. The ten nontrivial roots sum to $-1$, giving the numerator
above. Pooling all ten sectors with the same final target gives
$445/681\,472$. The accompanying notes derive the count in two ways.

\paragraph{Reproducibility.}
The \href{https://github.com/macklpgr/quantum-concentration/tree/v3/prime-copies}{proof files and programs}
include the two implementations of the search in Section~6,
their counts and instructions for reproducing the calculations.

\end{document}

%% file: decoder.tex
\section{A decoder from the cyclic permutation}\label{sec:decoder}
We first construct the instrument and compute its success effect.
The circuit measures only Pauli operators. A sum of other Clifford
operators will describe the effect and will be used only in the proof.

\subsection{Coordinates on copies}
On $W=F^{2n}$ put $[v,w]=r_v\cdot q_w-q_v\cdot r_w$ for
$v=(q_v,r_v)$. Use the Weyl operators
\[
 D(q,r)|x\rangle=\omega^{r\cdot(x+q/2)}|x+q\rangle,\qquad
 D(v)D(w)=\omega^{[v,w]/2}D(v+w).
\]
A Pauli measurement reads the exponent of the eigenvalue. A stabilizer
state is a common eigenray for a Lagrangian subspace of Weyl labels.
We use the elementary Clifford correspondence. A symplectic change
of basis is implemented by a Clifford with exact conjugation on these
Weyls. Indeed, start with the zero-character eigenstate for the new
$Z$ labels and translate by the new $X$ labels. This orthonormal
basis has the original Weyl action by the commutator law. Displacements
adjust characters. This also proves the code decoding rule used below.

Give $V=F^p\otimes W$ the sum bracket. Identify a vector of $p$ copy
coordinates with the unique polynomial of degree $<p$ interpolating
its entries at $i\in F$. Let $N$ be differentiation in this basis,
also acting on $V$ by the identity on $W$. It is skew for the dot
product. The Lagrange polynomial of the $j$th unit vector is
$1-(X-j)^{p-1}$, so $N_{ij}=(i-j)^{p-2}$. We have $N^p=0$ and
$g=\exp N$ is the cyclic permutation taking $f(i)$ to $f(i+1)$
by Taylor expansion. Here the exponential ends at degree $p-1$.
For any orthogonal copy matrix $G$, the computational permutation
$U_G|x\rangle=|Gx\rangle$ conjugates $D(v)$ to $D(Gv)$.
In particular $U_g$ fixes $\Psi=\psi^{\otimes p}$.

Let $c=6\kappa$, $J=\{3,5,\ldots,p-2\}$, $B=p^{|J|}$, and
$m_j(v)=[v,N^jv]$. Even moments vanish by skew adjointness.
The desired locus in phase space is
\begin{equation}\label{eq:locus}
 m_3(v)=c,\qquad m_j(v)=0\quad(j\in J,\ j>3).
\end{equation}

\subsection{The measurement rule}
At any point the measured labels span an isotropic space $L$.
Represent their eigenvalues by $\omega^{[a,v]}$ for $a\in L$.
The record determines the entire cell $v+L^\perp$. Begin with $L=0$
and maintain $NL\subseteq L$ and $Nv\in L^\perp$. Skew adjointness
gives $NL^\perp\subseteq L^\perp$, so these conditions hold on the cell.
On the symplectic quotient $A=L^\perp/L$ let $T$ be induced by $N$
and put $d=Nv\bmod L$. The uncertainty in $d$ is exactly $\operatorname{im} T$.

\begin{quote}
If there exists a nonzero $a\in\ker T$ with $[a,d]=0$, measure the
Weyl of a lift $\widetilde a\in L^\perp$, adjoin its label to $L$ and repeat.
Otherwise stop. Accept only if $\dim A=2$ and $m_3(v)=c$.
\end{quote}
All choices can be made by a fixed elimination rule.
Indeed $[\widetilde a,Nv]=-[N\widetilde a,v]$ is known because
$N\widetilde a\in L$. The enlarged space is isotropic and both
conditions persist on every outcome. The quotient dimension drops
by two each time, giving at most $pn$ independent readings.

For $j\ge3$ we have $m_j(v)=-[d,T^{j-2}d]$. These moments are
all zero if $A=0$. At any other stop $\ker T$ is a line and pairs
nontrivially with $d$. Thus $T$ has a single nilpotent block, of even
length $\ell=\dim A$, and $d\notin\operatorname{im}T=(\ker T)^\perp$
is cyclic. In particular
\[
 m_{\ell+1}(v)=-[d,T^{\ell-1}d]\ne0,\qquad
 m_j(v)=0\quad(j>\ell+1).
\]
The nonzero value is unchanged by adding $Tw$ to $d$, and forces
$\ell+1<p$. Consequently the accepting cells partition exactly
\eqref{eq:locus}. This justifies the test on a representative of a cell.

\subsection{The logical output on an accepted record}
The projected input is still fixed by $U_g$, since $gL=L$ and
$gv-v\in L^\perp$ preserve the measured character. Choose one representative $v$ by elimination and keep it for
the entire decoding step. Apply $D(-v)$ to pass to the zero character.
Here $D(u+l)=D(u)$ on the code for $u\in L^\perp$, $l\in L$, by
the Weyl law. For the logical labels modulo $L$ use the lifts
\[
 X=Nv,\qquad Z=N^2v/c .
\]
Indeed $[Z,X]=1$, $gX=X+cZ$, $gZ=Z$ and $gv-v=X+cZ/2$ modulo
$L$ since $T^2=0$. In the code take the origin $|0_L\rangle$ fixed
by $D(Z)$ and put $|t_L\rangle=D(tX)|0_L\rangle$.
Completing the pair and a basis of $L$ to a symplectic basis gives
a Clifford decoder. The phase of $U_g$ on $|0_L\rangle$
is one. Its ray is preserved, and its amplitude at the all-zero
word is nonzero because the projector averaging the Weyls of
$L+\langle Z\rangle$ has strictly positive origin diagonal. The
permutation $g$ fixes that word. It now follows by conjugating
$D(tX)$ that $U_g|t_L\rangle=\omega^{ct^2/2}|t_L\rangle$.

The shifted state is invariant under
\[
 D(-v)U_gD(v)=\omega^{-[v,gv]/2}D(gv-v)U_g,\qquad
 [v,gv]=m_1(v)+c/6 .
\]
Thus its logical amplitudes satisfy
\[
 f(t+1)=\omega^{c(t^2+t)/2+c/6-m_1(v)/2}f(t),\qquad
 f(t)=f(0)\omega^{ct^3/6-m_1(v)t/2}.
\]
The correction $\omega^{m_1(v)t/2}$ gives the prescribed ray on
every nonzero accepted branch. Use the same representative for
the displacement and correction. For example, let $v'=v+\alpha Z$.
Since $T^2=0$
on $L^\perp/L$ we have $NZ=N^3v/c\in L$. The measurement invariant
$NL\subseteq L$ then gives $N^2Z\in L$. Thus $Nv'$ and $N^2v'$
still represent $X$ and $cZ$ modulo $L$, so $[N^2v',Nv']=c$.
But $m_1(v')=m_1(v)+2\alpha$ by skew adjointness and $[Z,X]=1$.
The changed displacement contributes $\omega^{-\alpha t}$ up to a
common phase, exactly canceled by the change in correction.
The result is nonstabilizer. A one-site
Weyl eigenvector is either a coordinate vector or a quadratic phase
of full support, by solving its translation recurrence. A nonzero
cubic cannot agree with a quadratic on $F$.

\subsection{A linear-size implementation}\label{sec:stream}
Process one site of the block at a time, bringing in its $p$ digits
together. Run the measurement rule to a stop on the current prefix.
Make the acceptance decision only on the very last stop.
Every prefix step is a permissible global step by extending the
label by zero on later sites, since $N$ acts site by site.
At a prefix stop at most $(p-3)/2$ logical qudits remain,
by the bound on $\ell$ above.

Here is how to avoid touching the earlier physical digits again.
Keep the logical state displaced to zero character, with symplectic
coordinates on $A$, and retain $T,d$ and $\mu_1=m_1(v)$ classically.
The first prefix starts from empty data. Adding a site replaces
$T,d$ by $T\oplus N,d\oplus0$, leaving $\mu_1$ unchanged.
On measuring $D(a)$ on the retained register with exponent $e$,
choose $u\in A$ with $[a,u]=e$ and displace by $-u$.
This corresponds to exponent $[\widetilde a,v]+e$ before the
previous displacement, and to the new representative
$v+\widetilde u$ for any lift of $u$. The Weyl product changes
the net displacement only by a scalar. Pass to
$a^\perp/\langle a\rangle$ with the induced $T$, updating
\[
                 d\gets d+Tu\bmod\langle a\rangle,\qquad
 \mu_1\gets\mu_1+2[u,d]+[u,Tu]
\]
using the old data. These formulas follow by expanding the two
moments. Removing a fixed syndrome digit is valid even with
entanglement across the prefix boundary. At a final two-dimensional
stop use $c'=-[d,Td]$, logical labels $d,Td/c'$ if $c'=c$,
and the linear correction $\mu_1/2$.

At most $p+(p-3)/2$ digits are active. A nonzero Pauli label can
be mapped to a single momentum by one-site Clifford rotations and
controlled additions to collect its support, then measured and
cleared. In the resulting frame $a=Z_1$ we may take $u=eX_1$,
clear that digit and drop it. The induced basis on the remaining
digits is tracked classically, so no further change of basis is
needed at that step. This costs $O(p)$ one- and two-site Clifford
gates per step with arbitrary pair connectivity. Including decoding, the
quantum cost is $O(p^2 n)$ such gates and at most $pn$ single-site
readings. The classical finite-field elimination is separate.

\subsection{A formula for the success effect}
For $\lambda=(\lambda_j)_{j\in J}$ put
\[
 E_\lambda=\sum_{j\in J}\lambda_j N^j,\qquad
 G_\lambda=(I+E_\lambda/2)(I-E_\lambda/2)^{-1}.
\]
Skew adjointness makes these matrices orthogonal. They fix the constant and index vectors and
commute with the cyclic shift. The success projector is
\begin{equation}\label{eq:effect}
 P_c=\frac1B\sum_{\lambda\in F^J}\omega^{\lambda_3c/2} U_{G_\lambda}.
\end{equation}
Use the odd-dimensional phase point operators of Gross
\cite[Theorems 6--7]{gross}. Put $R|x\rangle=|-x\rangle$ and
$A_v=D(2v)R$. The symbol $\operatorname{tr}(A_vD(a))=\omega^{[a,v]}$ follows
from the unique fixed word of the affine reflection. Thus symbols
determine operators by character orthogonality and the Weyl basis.
A joint syndrome projector has symbol the indicator of its cell,
by averaging the character-weighted Weyls. Nested commuting
measurements give exactly these projectors at the leaves and
distinct leaves are orthogonal at their first split. Hence the
symbol of success is the indicator of \eqref{eq:locus}.

For $G=G_\lambda$ the trace of $A_v U_G$ has just the fixed word
$x=2(I+G)^{-1}q_v=(I-E_\lambda/2)q_v$. Its exponent is
$2r_v\cdot(x-q_v)=-[v,E_\lambda v]/2$, using skew adjointness.
Fourier inversion gives exactly the same indicator on the right of
\eqref{eq:effect}. No positivity assumption on a phase-space
distribution has been made. The argument does not require
$G_\lambda G_\nu=G_{\lambda+\nu}$, which can fail once $N^9\ne0$.

The projector commutes with a common Clifford on all copies. Indeed
a Clifford acts on $D(a)$ by a symplectic transformation and a
character, and hence on $A_v$ by the associated affine symplectic
transformation, by the symbol formula. Common symplectic changes
preserve the moments and common translations are constant in the
copy index, annihilated by $N$. For every $n$, $P_c$ thus kills
all stabilizer powers. The zero word is killed by \eqref{eq:effect}
and common Cliffords reach all stabilizers from it.

\subsection{The one-site test}\label{sec:test}
Suppose $n=1$ and $P_c\psi^{\otimes p}=0$. The same is true after
the common quadratic phase and Fourier transform defining $z$ in
Theorem~\ref{thm:words}. For $A,s\in F^\times$ choose the word
$w_i=A f(si)$ from that theorem. Then
\[
 (G_\lambda^{-1}w)_i=A(f(si)-6s^3\lambda_3).
\]
Taking the coefficient at $w$ in \eqref{eq:effect}, changing variables
$t=-6s^3\lambda_3$ and permuting the indices gives
\eqref{eq:words} with $b=-c/(12s^3)$. When $p\equiv2\bmod 3$ these
are all nonzero frequencies. When $p\equiv1\bmod 3$ just $s=1$
will suffice. In either case Theorem~\ref{thm:words} shows that
$\psi$ is a stabilizer. Together with the converse above this proves
the one-site zero set for each prescribed $\kappa$.

%% file: rigidity.tex
\section{Rigidity from cubic words}\label{sec:rigidity}

Only a small collection of coefficients of the success projector is needed.
We give the algebraic argument separately. Put $F=\mathbb F_p$ and
$\omega=\exp(2\pi i/p)$. For a nonzero vector $x=(x_y)_{y\in F}$ write
\[
 z_t=\sum_{y\in F}x_y\omega^{a y^2+t y},\qquad a\in F.
\]
The omitted Fourier normalization has no effect on homogeneous equations.

\begin{theorem}[Cubic words]\label{thm:words}
For $p\equiv1\bmod 3$ take $f(i)=i^3$ and fix one $b\in F^\times$.
For $p\equiv2\bmod 3$ take $f(i)=i^3-i$ and let $b$ range over
$F^\times$. Suppose that for each such $b$ and each $a\in F$ the vector $z$
satisfies
\begin{equation}\label{eq:words}
 \sum_{t\in F}\omega^{bt}\prod_{i\in F}z_{A(t+f(i))}=0
 \qquad(A\in F^\times).
\end{equation}
Then $x$ is a stabilizer ray.
\end{theorem}

The proof has two stages. We choose $a$ so that the valuations
of the interpolating coefficients of $z$ are controlled by its
constant and linear terms. We then use the word equations to
show that the amplitude ratios are roots of unity. With all
frequencies available the second stage uses Fourier inversion.
For one frequency we must first exclude cancellation, including
a possible tie between linear and nonlinear terms in an
exponential series.

\subsection{A Fourier basis chosen by valuation}
Let $h=p-1$. Embed the field generated by $\omega$ and the $x_y$ into
a finite extension of $\mathbb Q_p$. Indeed, map a finite transcendence
basis over $\mathbb Q(\omega)$ to algebraically independent elements of
$\mathbb Q_p$ (by uncountability), and extend to the remaining finite
algebraic extension in $\overline{\mathbb Q}_p$. Only algebraic equalities and nonvanishing are transported.
We never transport complex conjugation or a norm.
Normalize the valuation by $v(\pi)=1$ for $\pi=\omega-1$.
Then $v(p)=h$ by factoring $p=\prod_{j=1}^{h}(1-\omega^j)$.
Use $v(0)=+\infty$. We distinguish reduction in the residue
field of the extension from reduction modulo $p$ of coefficients
in $\mathbb Z_p$. In the latter case vanishing costs at least
$h$ units of valuation.

Write $\langle t\rangle$ for the Teichm\"uller representative of $t$,
the root of $X^p=X$ in $\mathbb Z_p$ reducing to $t$. These lifts are
multiplicative. They provide an integral interpolation basis
$1,\langle t\rangle,\ldots,\langle t\rangle^h$ since their differences
are units. For every $u\in F^\times$,
\begin{equation}\label{eq:gauss}
 \omega^{ut}=\sum_{j=0}^h g_j\langle u\rangle^j\langle t\rangle^j,
 \quad g_0=1,\quad v(g_j)=j,\quad
 v\left(\sum_t\omega^{ut}\langle t\rangle^j\right)=h-j
 \quad(1\le j\le h).
\end{equation}
To see the coefficient claim expand $(1+\pi)^t$ at the integer
representatives $0,\ldots,h$. The interpolant of $\binom{t}{k}$ has
coefficients in $\mathbb Z_p$ and reduces to an ordinary polynomial
of degree $k$ with leading coefficient $1/k!$. Terms of index $k<j$
in the coefficient of degree $j$ therefore cost at least $h+k$ in
valuation, with $k=0$ contributing exactly zero.
For $1\le j<h$ the sum in \eqref{eq:gauss} is
$h g_{h-j}\langle u\rangle^{h-j}$, since the nonzero lifts form
the group of $h$th roots of unity. At $j=h$ the sum is $-1$, as
only $t=0$ is omitted from the full character sum.

With $0^0=1$, the expansion in \eqref{eq:gauss} also holds at $u=0$.
Set $M_j=\sum_y x_y\langle y\rangle^j$. Define
\[
 r_0=\min_{0\le l\le h/2}\{v(M_{2l})+l\},\qquad
 r_1=\min_{0\le l<h/2}\{v(M_{2l+1})+l+1\}.
\]
At least one minimum is finite by invertibility of interpolation.
Write $z_t=\sum_{j=0}^h z[j]\langle t\rangle^j$. From
\[
 z[j]=g_j\sum_{l=0}^h g_l\langle a\rangle^l M_{j+2l}
\]
we get $v(z[2s])\ge r_0+s$ and $v(z[2s+1])\ge r_1+s$.
Positive moment indices wrap modulo $h$ into $\{1,\dots,h\}$, which
only increases the slack. We can attain equality for both $s=0$
bounds with a common $a$. An infinite minimum means that all
moments of that parity vanish. For each finite minimum, divide the
polynomial in $\langle a\rangle$ by a coefficient of least valuation
before reducing. The resulting nonzero polynomials have degrees at
most $h/2$ and $h/2-1$. Their sum of degrees is at most $p-2$, so
at least two choices of $a$ remain.

Scale by a coefficient of minimal valuation. With the same notation,
\begin{equation}\label{eq:parity}
 v(z[0])=\alpha_0,\quad v(z[1])=\alpha_1,\quad
 \min(\alpha_0,\alpha_1)=0,\qquad v(z[2s+j])\ge s+\alpha_j
 \quad(j=0,1).
\end{equation}
In particular the residue function is affine.
Our aim is to show, after division by $z[0]$, that
\begin{equation}\label{eq:slope}
 z[0]=1,\qquad v(z[j])\ge j/2\quad(1\le j\le h),
 \qquad z_t^p=1\quad(t\in F).
\end{equation}
This suffices. Write $z_t=\omega^{P(t)}$ with $P(t)\in F$. Then
$v(z_t-1)\ge1$ for every $t$. Integral interpolation therefore gives
$v(z[j])\ge1$ for all $j\ge1$, including $j=1$. Reducing
$(z_t-1)/\pi$ now gives $P(t)$, and the slope bound removes every
degree $j\ge3$. The remaining polynomial is over $F$ by interpolation
of its values there. Since $z[0]=z_0$, the normalization uses only
ratios of the original Fourier coordinates. Injectivity transfers
these quadratic-phase identities back to $\mathbb C$. Undoing the
Fourier transform and the quadratic phase preserves stabilizers.

\subsection{When cubing is bijective}
Here \eqref{eq:words} with all $b\ne0$ makes
$\prod_i z_{A(t+f(i))}$ constant in $t$. If the affine residue in
\eqref{eq:parity} had nonzero slope, taking $A=1$ would give a
polynomial of degree $p$ over the residue field, constant on $F$ and
having a repeated root because $f(0)=f(1)$. This is impossible since
such a polynomial is a constant plus a nonzero multiple of $T^p-T$.
Thus $z$ has full support. Divide by $z[0]$.

Choose $u$ with $u+f(i)\ne0$ for all $i$, possible since $f$ misses a
value. For each $A$ the product $\prod_i z_{y+A(u+f(i))}$ is constant
in $y$. Multiplication over $A\ne0$ makes $(\prod_{t\ne y}z_t)^p$
constant, giving $z_y^p=1$. Now $v(z[1])\ge1$ by interpolation, and
\eqref{eq:parity} gives \eqref{eq:slope}.

\subsection{One frequency when \texorpdfstring{$p=3m+1$}{p = 3m + 1}}\label{sec:slope}

Now $h=3m$, with $m\ge2$ even, and $f(i)=i^3$.
There is only one given $b$. We first show $\alpha_1\ge1/2$.
Suppose $\alpha=\alpha_1<1/2$. Expand \eqref{eq:words} in the lifts
$\langle A\rangle$ and collect total degrees $D\equiv1\bmod h$.
Their sum must vanish since the multiplicative characters are independent.
We show that the term using $z[1]$ in every factor is the unique
lowest contribution, once terms with the same multiset of indices
are grouped.

For $D=p$ the sum of the products $\prod_i\langle t+i^3\rangle^{j_i}$
over all distinct arrangements of the indices $j_i$ reduces modulo
$p$ to a polynomial in $t$ of degree at most $p-m$, as a function on
$F$. Indeed before reducing $t^p=t$ the degree is at most $p$,
and scaling $t$ by any cube scales the polynomial by that cube to
the power $p$, by permuting the indices. Thus exponents are congruent
to $p$ modulo $m$. Integral interpolation puts every lifted
coefficient above degree $p-m$ in $p\mathbb Z_p$, since we have
factored out the amplitudes before grouping. The constant term
has zero Fourier sum. By \eqref{eq:gauss} the Fourier sum at $b$
therefore has valuation at least $h-(p-m)=m-1$.
For the all-ones choice the residue polynomial is
\[
 \prod_i(T+i^3)=T(T^m-1)^3 .
\]
The term of degree $p-m$ has coefficient $-3$, so this sum has
valuation exactly $m-1$. Its contribution, including the amplitudes,
has valuation $p\alpha+m-1$. Every other multiset with $D=p$
has $o<p$ odd indices. By \eqref{eq:parity} its amplitude
valuation is at least $p\alpha+(p-o)(1/2-\alpha)>p\alpha$.
For $D\ge2p-1$ the amplitude valuation alone is at least
$p\alpha+h/2$, which suffices. At $D=1$ the Fourier sum accompanying
$z[1]z[0]^{p-1}$ is
\[
 \left(\sum_i\omega^{-bi^3}\right)
 \left(\sum_t\omega^{bt}\langle t\rangle\right).
\]
The first factor has valuation $m$, by \eqref{eq:gauss} and summing
the lifted powers $3j$ over $i$ (the constant contributes $p$).
Hence the valuation including the amplitudes is at least
$\alpha+m+h-1>p\alpha+m-1$, a contradiction.

We can therefore normalize $z[0]=1$, and the coefficient bound in
\eqref{eq:slope} holds. To prove the remaining torsion assertion
we now use logarithms.

\subsection{Linear terms in the logarithm}
For $v(u)>0$ use the convergent power series for $\log(1+u)$.
It is additive on products of such units. On the smaller disc
$v(u)>1$ we have $\exp(\log(1+u))=1+u$. These power-series
identities follow from the formal ones by convergence. Indeed
$v(j!)\le j-1$ and $v(j)\le j-1$ for $j\ge1$, so substitution
in the inverse identity costs at most $D-1$ in denominators
at total degree $D$, and the logarithm alone loses only
$O_p(\log D)$ in its addition identity. Write
\[
 \log z_x=\sum_{d=1}^h L_d\langle x\rangle^d,\qquad
 \ell_d=v(L_d),\qquad w_d=\ell_d+m-d.
\]
The coefficient estimates are
\begin{equation}\label{eq:logs}
 \ell_d\ge d/2\quad(2\le d\le h),\qquad \ell_1\ge(1-h)/2 .
\end{equation}
Indeed, set $U=z-1$. In $U^k/k$ with $p\nmid k$, reducing positive
degrees modulo $h$ can only weaken the required bound.
For $U^p$, the mixed terms have a factor $p$ and valuation at least
$h+p/2$. Pure $p$th powers of terms of degree $d$ return to degree $d$
with valuation at least $pd/2$. This proves the bounds for $k=p$.
For $k=2p$ the square of the degree-one term of $U^p$, divided by $2p$,
has valuation at least $1$ in degree two. All other terms after
division have valuation at least $3p/2-h>h/2$.
For $k\ge3p$ divisible by $p$ we have
$k/2-h\,v_p(k)>h/2$. For $v_p(k)=1$ use $k\ge3p$.
For $j=v_p(k)\ge2$ use $k\ge p^j>(2j+1)(p-1)$, by induction
from $j=2$ and $p\ge7$.
Interpolation is finite and commutes with these limits.
This proves \eqref{eq:logs}.

It would be unsafe to exponentiate the individual logarithms
at this stage, since they could lose torsion information.
Let $G_A(t)=\prod_i z_{A(t+i^3)}$. Then $v(G_A(t)/G_A(0)-1)>1$.
In the product expansion all terms of total degree at least three
already have this bound. In degrees one and two the symmetric sums
of lifted powers are constant modulo $p$ as functions of $t$.
Indeed their ordinary polynomials modulo $p$ have top coefficient
$p$ or $\binom p2$, and the only possible other exponents differ
from the top by multiples of $m$. At $m=2$ a degree-two sum
can have a constant term, which disappears on subtraction.
For example, at seven $z_t=\omega^{t^2}$ gives
$G_A(t)=\omega^{-A^2}$. Its logarithm vanishes although the product
is not one. This is why we use the ratio.
Since $G_A(0)$ is a unit, the ratio lies in the inversion disc
and is the exponential of its logarithm. Put
\[
 T_d(t)=\sum_i \langle t+i^3\rangle^d,\qquad
 T_d(t)-T_d(0)=\sum_{e=1}^h B_{de}\langle t\rangle^e .
\]
Dividing \eqref{eq:words} by $pG_A(0)$ gives
\begin{equation}\label{eq:exp}
 0=\frac1p\sum_t\omega^{bt}
 \exp\left(\sum_{d,e=1}^h L_d B_{de}\langle A\rangle^d
              \langle t\rangle^e\right).
\end{equation}
Take coefficients in the multiplicative characters of $A$, with
indices in $1,\ldots,h$ including $h$ for the trivial character.
The constant from the exponential sums to zero. Its linear part
in character $d$ has valuation exactly $w_d$, since it is
\begin{equation}\label{eq:linear}
 \frac{L_d}{p}\left(\sum_i\omega^{-bi^3}\right)
                \left(\sum_t\omega^{bt}\langle t\rangle^d\right).
\end{equation}
The issue is whether higher powers can cancel this term.

\subsection{Why the higher powers cannot cancel}

For each nonzero coefficient $L_d B_{de}$ let $u_{de}=v(L_dB_{de})$.
Write $e_d$ for $d-m$ reduced to $1,\ldots,h$ modulo $h$.
We use the two estimates
\begin{equation}\label{eq:bounds}
 u_{de}-e\ \ge\ w_d,\qquad
 u_{de}\ \ge\ (m+e)/2 .
\end{equation}
When $e\ne e_d$ the first has slack at least $m$ and the second at
least $m/2$. To verify them, cube scaling gives $e\equiv d\bmod m$.
In the reduction of $T_d$ modulo $p$ only powers of degree at most
$d-m$ survive, since $\sum_i i^{3j}=0$ for $0\le j<m$ in $F$.
Thus $v(B_{de})\ge h$ when $e>d-m$, using $B_{de}\in\mathbb Z_p$.
For $\Delta=e-(d-m)$ the first slack is $v(B_{de})-\Delta$.
Since $\Delta\in m\mathbb Z$ and $\Delta\le h$, this is at least $m$
except at $\Delta=0,h$, both giving $e=e_d$.
For the second, if $e\le d-m$ use
$\ell_d\ge d/2$. If $e>d-m$ and $d\ge2$ use
$\ell_d+h\ge d/2+h$. At $d=1$ we have
$\ell_1+h\ge(h+1)/2$ and $e\in\{1,m+1,2m+1\}$, as needed.

All individual terms in the exponential now have valuation greater
than one, so expand it as a product of exponential series. A factor
of multiplicity $k$ with valuation $u$ contributes
\[
 ku-v(k!)=s_p(k)u+(k-s_p(k))(u-1),
\]
where $s_p(k)$ is the base-$p$ digit sum, by counting factors of $p$
in $k!$. Moreover $k\equiv s_p(k)\bmod h$, so both lifted powers are
unchanged if we replace each multiplicity by its digit sum. We can
thus count $q$ factors after these replacements and add a strictly
positive valuation cost if any replacement changed a multiplicity.

For the resulting list $(d_i,e_i)_{1\le i\le q}$ with $q\ge1$ put
$S=\sum_i e_i$ and let $S^*$ be its representative in $1,\ldots,h$.
The output character is $D=\sum_i d_i\bmod h$ in the same convention.
By \eqref{eq:gauss}, after Fourier summation and division by $p$, the
term has valuation at least
\begin{equation}\label{eq:cost}
 \sum_i u_{d_i e_i}-S^*
 \ \ge\
 \max\left\{\sum_i w_{d_i}+S-S^*,\ \frac{qm+S}{2}-S^*\right\}.
\end{equation}
Both bounds apply. To justify all regroupings, note that each
$u_{de}\ge(m+1)/2\ge3/2$. Before digit reduction a term of
total multiplicity $K$ thus has valuation at least $K/2-h$ even
after division by $p$, since $v(k!)\le k$. Only finitely many
terms can lie below any fixed valuation threshold.

\paragraph{No negative minimum.}
If some $w_d<0$, take a smallest one. A nonlinear term with $q=1$
has paid the extra digit-sum cost and cannot cancel it. For $q\ge3$
the second bound in \eqref{eq:cost} is at least $(qm-h)/2\ge0$.
For $q=2$ negativity requires $2m<S\le3m$, with both $e_i=e_{d_i}$
since any other choice costs an extra $m/2$. But then
$D=S-m\in(m,2m]$, where $w_D\ge m-D/2\ge0$. Thus the chosen linear
term cannot cancel.

\paragraph{No zero minimum.}
Now all $w_d\ge0$. A nonlinear term of valuation zero must have
unchanged multiplicities, $S\le h$, and every $w_{d_i}=0$ with
$e_i=e_{d_i}$, by the first bound in \eqref{eq:cost}. By
\eqref{eq:logs} its possible indices are
\[
 d_i=1,\ e_i=2m+1,\qquad\text{or}\qquad
 2m\le d_i\le3m,\ e_i=d_i-m\ge m.
\]
Since $q\ge2$ the first alternative violates $S\le3m$.
If $q=2$, then $2m\le S\le3m$ and $D=S-m\in[m,2m]$.
Of these only $2m$ could have $w_D=0$.
If $q=3$, all three indices are $d_i=2m$, and $D=3m$.
Larger $q$ are impossible. In particular $D=1$ does not occur
as $m\ge2$. Thus cancellation at each zero of $w_d$ requires
$d\in\{2m,3m\}$, and any zero forces $w_{2m}=0$.

Look instead at character $D=m$. Its linear part has positive
valuation. The only possible nonlinear term of valuation zero is
the square of the term $(d,e)=(2m,m)$ with coefficient $1/2$.
It really has valuation zero if $w_{2m}=0$, since
$B_{2m,m}\equiv-\binom{2m}{m}\not\equiv0\bmod p$ and
\eqref{eq:gauss} is exact at $2m$. This unique term cannot cancel.

\paragraph{Conclusion.}
If any $L_d$ remains nonzero, the smallest finite $w_d$ is positive.
The first bound in \eqref{eq:cost} makes every nonlinear term strictly
larger, again impossible. Hence $\log z_x=0$ for every $x$.
Since $v(z_x-1)\ge1/2$, the binomial expansion gives
$v(z_x^p-1)>1$. The logarithm is injective there, so $z_x^p=1$.
This finishes \eqref{eq:slope} and proves Theorem~\ref{thm:words}.
\hfill$\square$

%% file: probability.tex
\section{Success uniformly in the number of sites}\label{sec:prob}
Write
\[
 Q_n(\psi)=\|P_c\psi^{\otimes p}\|^2,\qquad
 F_* = F_{\rm stab}(\psi),\qquad \delta=1-F_* .
\]
We need uniformity in two different limits. The first is approach
to a stabilizer. The second is increasing $n$ with $F_*$ tending
to zero. We treat the latter by a Pauli moment bound.

\subsection{One excitation and an affine line}
No $G_\lambda$ with $\lambda\ne0$ has a column of weight one.
Indeed $G_\lambda^t$ fixes both the constant and index vectors,
so such a column would be the corresponding identity column.
Commutation with the cyclic shift would then give $G_\lambda=I$,
impossible since $N$ is a regular nilpotent and $E_\lambda\ne0$.
The same holds for rows.

Apply a common Clifford so that
$\psi=\sqrt{1-\delta}|0\rangle+\sqrt\delta\,\xi$ with
$\xi\perp|0\rangle$ of norm one, up to global phase.
Let $Y$ be the sum of the $p$ products with one $\xi$ and all
other entries $|0\rangle$. It has squared norm $p$, and for
$\lambda\ne0$ its computational support is disjoint from that of
$U_{G_\lambda}Y$ by the column property. Thus $\|P_cY\|^2=p/B$.
As the zero word is killed, the triangle inequality and a union
bound on pairs of excitations give
\begin{equation}\label{eq:tangent}
 \sqrt{Q_n(\psi)}\ge
 \sqrt{p\delta/B}(1-\delta)^{(p-1)/2}
       -\sqrt{\binom p2}\,\delta .
\end{equation}
In particular $Q_1\ge c_1\delta$ for some $c_1>0$ depending only
on $p$, by the one-site zero set and compactness away from the
stabilizers. There are only finitely many choices of $\kappa$.

Each $G_\lambda$ preserves the exact linear span of the $p$ entries
of a word in $(F^n)^p$. Retain just the orthogonal blocks of
$P_c$ for which this span is a line through the origin.
For such a line $L$ let $\psi_L$ be the restriction, of squared
norm $r_L$. The zero word contributes nothing. Identifying $L$ with
$F$ gives the one-site action. Every one-site stabilizer on $L$
embeds as a stabilizer on $n$ sites by a linear change of coordinates
and adjoining zeros. Since the origin attains the maximum, the
normalized restriction has stabilizer fidelity $F_*/r_L$. We obtain
\begin{align}
 Q_n(\psi)&\ge\sum_L r_L^p Q_1(\psi_L/\sqrt{r_L})
 \ge c_1\sum_L r_L^{p-1}(r_L-F_*)\notag\\
 &\ge c_1 F_*^{p-1}(1-F_*) . \label{eq:lines}
\end{align}
The last step counts each nonzero point once. In particular positive
success at every finite $n$ already follows without an inverse theorem.

\subsection{Small fourth moment}
Put $M=p^n$, $f(v)=|\langle\psi,D(v)\psi\rangle|^2$ and
$\mu=M^{-1}\sum_{v\in W} f(v)^2$. Weyl orthogonality gives
$\sum_v f(v)=M$. For $\lambda\ne0$, trace out all but one copy
of $U_{G_\lambda}\Psi$ to obtain $\rho$. Its squared Weyl moments
are $\prod_i f(a_i v)$ by conjugation, where $a_i=G_{\lambda,1i}$.
The row has at least three nonzero entries. Weight two would give
$a+b=a^2+b^2=1$, hence $2ab=0$. Write $x_v=\sqrt{f(v)}$.
Weyl expansion of the overlap gives
\[
 |\langle\Psi,U_{G_\lambda}\Psi\rangle|^2
 \le \langle\psi,\rho\psi\rangle
 \le M^{-1}\sum_v x_v\prod_i x_{a_i v}\le\mu .
\]
Indeed, keep three nonzero row coefficients and apply H\"older
to the four factors, each of fourth moment $\mu$ in this normalization.
Hence \eqref{eq:effect} implies
\begin{equation}\label{eq:small}
 Q_n(\psi)\ge B^{-1}(1-(B-1)\sqrt\mu)\ge 1/(2B)
 \quad\text{if}\quad \mu\le [2(B-1)]^{-2}.
\end{equation}

\subsection{Large fourth moment}
We give the qualitative inverse estimate with its additive input.
The argument controlling the symplectic rank follows the qubit
strategy of Arunachalam, Bravyi and Dutt
\cite[Theorem 2.3, Fact 2.5 and Claim 2.6]{abd}. For every fixed $0<\gamma\le1$,
\begin{equation}\label{eq:inverse}
 \mu\ge\gamma\quad\Longrightarrow\quad F_*\ge c(p,\gamma)>0 .
\end{equation}
Throughout this argument implicit constants may depend on $p,\gamma$.
Expanding $|\psi\rangle\langle\psi|$ in the Weyl basis and pairing
it with its conjugate by $D(v)$ gives the self-duality
\[
 f(v)=M^{-1}\sum_{u\in W}\omega^{[v,u]} f(u).
\]
This is the qudit identity of \cite[Lemma 14]{adis} with
$p_\psi=f/M$. Our normalization is unitary. Parseval applied to
the convolution of $f$ with itself, then Jensen under the probability
$f(v)/M$, gives
\[
 \sum_{x,y,z} f(x)f(y)f(z)f(x+y-z)
   =M^2\sum_v f(v)^4\ \ge\ \gamma^3 M^3 .
\]
Put $\tau=\gamma^3/8$ and $S=\{v:f(v)\ge\tau\}$.
Terms with at least one small factor contribute at most $4\tau M^3$,
since the other three arguments can be summed independently.
Thus $|S|\asymp M$ and there are $\gg M^3$ additive quadruples in
$S$, using $f\le1$ and $|S|\le M/\tau$. By
Lemma~\ref{lem:additive} a subspace $V_0$ of size $O(M)$ contains
$\gg M$ elements of $S$.

If the restriction of the bracket to $V_0$ has rank $2r$, split off
a nondegenerate summand $U$ of dimension $2r$. Symplectic basis
completion and Parseval on the reduced state of the first $r$ qudits
give $\sum_{v\in U} f(v)\le p^r$. For any subspace the sum of $f$
on any coset is at most its sum on the subspace, by self-duality,
nonnegativity and character orthogonality. Consequently
\[
 M\ll \sum_{v\in V_0} f(v)\le |V_0|p^{-r},
 \qquad\text{so}\quad p^r=O(1).
\]
A maximal isotropic subspace of $V_0$ has index $p^r$, hence
$f$-mass $\gg M$ by the same coset argument. Extend it to a
Lagrangian. Its $f$-mass divided by $M$ is the sum of squared
probabilities in the associated stabilizer basis, by finite Fourier
orthogonality. This is at most $F_*$, as in
\cite[Corollary 32 and Remark 33]{adis} for qudits and
\cite[Corollary 7.4]{gikl} for qubits. This proves
\eqref{eq:inverse}. Combining \eqref{eq:small}, \eqref{eq:inverse}
and \eqref{eq:lines} proves the uniform lower bound.
Appendix~\ref{sec:constant} gives a closed, very small value.
No inverse theorem for another local dimension is assumed.

\begin{lemma}\label{lem:additive}
Fix $0<\eta\le1$. If a finite set $S$ in an $F$-vector space has size $s>0$ and at least
$\eta s^3$ ordered solutions of $x-y=z-w$ in $S^4$, then a subspace
of size $O_{p,\eta}(s)$ contains $\gg_{p,\eta}s$ elements of $S$.
\end{lemma}
\begin{proof}
Here are short versions of the Balog--Szemer\'edi--Gowers and bounded
torsion Freiman--Ruzsa arguments, using the minimal-growth lemma
of Petridis \cite{petridis}. Let $D$ consist of the differences with
at least $\eta s/2$ representations. Then $|D|\le 2s/\eta$. Join
$x,y\in S$ if $x-y\in D$, allowing loops. At least $\rho s^2$
ordered pairs are joined, where $\rho=\eta/2$, by bounding all
other contributions to the energy by $\eta s^3/2$.

Choose a random vertex and let $B'$ be its neighborhood.
With probability at least $\rho/2$ this has size $\ge\rho s/2$.
Call a pair bad if it has fewer than $\epsilon s$ common neighbors.
The expected number of ordered bad pairs in $B'$ is at most
$\epsilon s^2$. Choosing $\epsilon=\rho^3/256$, we can have
$|B'|\ge\rho s/2$ and at most $|B'|^2/16$ bad pairs simultaneously,
by Markov's inequality. Indeed the probability of more than
$\rho^2 s^2/64$ bad pairs is at most $\rho/4$. Delete vertices in $B'$ having more than
$|B'|/4$ bad partners there. The remainder $A$ has size $\gg_\eta s$.

Each $x,y\in A$ admit at least $|B'|/2$ middle vertices in $B'$
good for both. Each gives at least $(\epsilon s)^2$ walks of length
four from $x$ to $y$ through that middle vertex. Fix one pair
$(x,y)$ for each $d=x-y\in A-A$. The list of successive differences
in $D^4$ sums to $d$, hence identifies the pair and then the walk.
Thus $|A-A|\ll_\eta |D|^4/s^3\ll_\eta s$.

Minimize $K=|X-A|/|X|$ over nonempty $X\subset A$, so $K=O_\eta(1)$.
For every finite $C$ we have $|X-A+C|\le K|X+C|$. Indeed, add
translates by $c\in C$ one by one. If $Y\subset X$ consists of the
points whose translates by $c$ were already counted in $X+C$, then
at most $|X-A|-|Y-A|\le K(|X|-|Y|)$ new points are added on the
left. Iteration gives $|X-jA|\le K^j|X|$. Consequently
\[
 |3A-A|\le |3A-X|\,|X-A|/|X|\le K^4|X|.
\]
For the first inequality choose one representation of each difference
and insert all $x\in X$ as intermediate points, giving distinct pairs.
Take a maximal collection of disjoint translates $u+A$ for $u\in 2A-A$.
Their centers form a set $C_0$ of size at most $K^4$, and
$2A-A\subset C_0+A-A$. Thus
$\operatorname{span}(C_0)+A-A$ contains zero and is closed under
addition of elements of $A$. It contains $\operatorname{span}(A)$
in characteristic $p$, and has size at most $p^{|C_0|}|A-A|$.
Take $V_0=\operatorname{span}(A)$.
\end{proof}

%% file: lower.tex
\section{What fewer copies can do}\label{sec:lower}

A divisibility condition on permutation orbits has two uses.
It bounds the success probability near stabilizers for every prime
and, in the next section, rules out every nonzero success map at
certain primes.

\subsection{Fine records and divisibility}\label{sec:orbits}
Suppose a protocol on $k<p$ copies is exact for $C_\kappa$.
In the converses it suffices to assume exactness on a set of
positive Haar measure. There is no lower bound on the probability
of success in this assumption.

We use the branch reduction for qutrit concentration
\cite[Lemmas 3--5, 9]{clarke}. Truncate the protocol at any finite depth
and count unfinished histories as failures. Choose its classical
randomness up front, including choices for each history, and refine
discards by computational measurements without feedback.
A fine success map $K$ is linear from the $kn$ inputs to the
output site. For almost every seed, simultaneously on all such records,
\[
                    K\psi^{\otimes k}\in\mathbb C C_\kappa
                    \qquad\text{for every }\psi.
\]
Indeed, no nonnegative contribution outside the target ray can
cancel in the sum of output density operators. Apply this observation
to a finite spanning family of promised powers, and take a countable
union of null sets over the depths. Such powers span the symmetric
space since a nonzero homogeneous polynomial cannot vanish on a set
of positive sphere measure (extend radially and use polynomial
uniqueness). Bounds uniform in depth pass to the full protocol by
monotone convergence.

Feed halves of maximally entangled pairs through a nonzero $K$.
The resulting Choi vector is proportional to a stabilizer.
A nonzero Pauli projection of a stabilizer either preserves the ray
or replaces one generator by the measured label after clearing the
others against it. Removing the resulting fixed computational
digits preserves the stabilizer form. Thus for some affine space
$H$ and quadratic polynomial $Q$ on it we have, up to a common scalar,
\[
 K(t,x)=\mathbf1_H(t,x)\omega^{Q(t,x)},\qquad x\in(F^n)^k.
\]
For clarity, the pure phase form follows by considering the Lagrangian
of a stabilizer ray. Its diagonal part cuts out an affine subspace
with direction equal to the projection of the Lagrangian onto its
translation coordinates, by isotropy and dimension. The corresponding
translations preserve support and absolute value. Choosing a linear
lift $q\mapsto(q,r(q))$, the exponent relative to a supported point
$x_0$ is $r(q)\cdot(x_0+q/2)$ minus the linear stabilizer character,
which is quadratic as claimed.

Let $H'$ be the projection onto $x$ and let $O$ be any orbit of
permutations of the $k$ blocks in $(F^n)^k$. The coefficient of the
corresponding monomial in the amplitudes of $K\psi^{\otimes k}$ is
\[
 v_t=\sum_{x\in O\cap H'}\mathbf1_H(t,x)\omega^{Q(t,x)},
 \qquad v_t=\omega^{\kappa t^3} v_0 .
\]
We claim $p\mid |O\cap H'|$. Every nonempty fiber over $x$ is a
singleton, or all such fibers equal $F$, since their direction is
fixed. Equal sums of $p$th roots of unity have lengths congruent
modulo $p$ by the cyclotomic polynomial $1+\cdots+X^{p-1}$.
For singleton fibers, summing these congruent lengths over $t$ proves
the claim. For full fibers the lengths are equal, so even the exponent
multisets in the two sums agree. In $F$ this gives
\[
 \sum_{x\in O\cap H'}(Q(t,x)-Q(0,x))=|O\cap H'|\,\kappa t^3.
\]
Comparison of degrees proves divisibility since $p>3$.

More generally one can replace $\kappa t^3$ by any function on $F$
whose degree as an interpolating polynomial is greater than two.
Subtract the exponent at zero before comparing degrees. All the obstructions in
this section and Section~\ref{sec:finite} apply unchanged to any
flat phase of this kind, and to its Clifford images.

\subsection{Quadratic decay near every stabilizer}
Apply a common Clifford so that the nearest stabilizer is the
origin. This changes $K$ by precomposition and preserves the
argument above. Every orbit comprising the zero word or a word
with just one nonzero block has size at most $k<p$. It must miss
$H'$. Every fine success map therefore kills the whole subspace
with zero or one excitation. The sum of the success effects is
a contraction. On expanding the input in the origin and its
orthogonal complement and bounding the probability of a pair
of excitations, we get, for every $n$ and $\psi$,
\begin{equation}\label{eq:quadratic}
               \Pr(\text{success})\le \binom{k}{2}\delta^2 .
\end{equation}
Nonstabilizers approach any stabilizer at fixed $n$ by finiteness.
This proves the necessity in Theorem~\ref{thm:main}.

The same argument gives higher powers of $\delta$ for small $k$.
An orbit with $r$ nonzero blocks has size at most
$(k)_r=k!/(k-r)!$. If $k!<p$ every fine success map vanishes.
Otherwise let $s$ be the least $r$ with $(k)_r\ge p$. The subspaces
with fewer than $s$ excitations are killed, so success is at most
$\Pr[\operatorname{Bin}(k,\delta)\ge s]\le\binom{k}{s}\delta^s$.
When $s$ exists, this bound permits positive success at every $\delta>0$.

\subsection{A bound for mere positivity}\label{sec:binary}

\begin{proposition}\label{prop:binary}
If $1\le k<p$ and a protocol exact as above succeeds with positive
probability on every pure nonstabilizer, then
\[
  p\le 5\cdot 2^{k-7},\qquad k\ge\frac{\log_2 p}{1-\alpha},
\]
where $\alpha\approx0.227092$ is the unique solution of
$H_2(\alpha)=1-\alpha$ in $(0,1/2)$ for the binary entropy $H_2$.
The factor $1/(1-\alpha)$ is about $1.294$. The first bound gives the minimum $p$ for $p=5,7$ and at least nine
copies for $p=11,13,17,19$.
\end{proposition}
\begin{proof}
Feed the state $(|0\rangle+|1\rangle)/\sqrt2$ padded by zeros.
This is a nonstabilizer by its support. Fixing the
padding to zeros gives a nonzero map on $k$ single-site inputs
for some success record. Apply the preceding divisibility argument
to this map. Its $H'\subset F^k$ contains a binary word. The orbit divisibility
just proved excludes all constant words and all words with a
single exceptional coordinate. In particular $k\ge3$.

Intersect $H'$ with the layer $\sum_i x_i=s$ of the chosen word,
obtaining an affine space $A$ of dimension $d$. In that layer
the lines through $(s/k)\mathbf1$ in directions
$e_i-\mathbf1/k$ consist of forbidden words. Their directions
span the translation space of the layer. An affine hyperplane
would meet at least one such line, so $d\le k-3$.
Because $k<p$, binary words in the layer all have the same weight
and form one permutation orbit in $F^k$. Consequently
$|A\cap\{0,1\}^k|$ is a positive multiple of $p$.

Project $A$ bijectively onto $d$ coordinate positions. The binary
points in the projection that lift to binary words are exactly
the vertices of $\{0,1\}^d$ where each of the remaining affine
forms takes a value in $\{0,1\}$. We have $2^d\ge p$, hence $d\ge3$.
We claim that the fraction of such vertices is at most $5/8$.

Suppose it is larger. Each affine form must then be binary on more
than $5/8$ of the vertices. If two nonzero coefficients $a,b$ satisfied $a\ne\pm b$, fixing the other variables would give four distinct
values, with at most two allowed. Thus after complementing some
variables the nonzero coefficients are all equal for that form.
With at least four such variables, fixing all but four gives five
distinct values since $p\ge5$. Their multiplicities are
$1,4,6,4,1$, again giving at most $5/8$ allowed.
With zero or one variable, allowing more than $5/8$ means allowing
every vertex. With two or three, a form excluding any vertex while
allowing more than $5/8$ excludes exactly a quarter.
For two variables it excludes a single assignment, and for three
it excludes the two opposite vertices of weights zero and three.
In either case its forbidden set in the original cube is an
affine subspace of codimension two over $\mathbb F_2$.

Two distinct such subspaces have union of density at least $3/8$.
Hence all nonempty forbidden sets coincide, and the number of
accepted vertices is either $2^d$ or $3\cdot 2^{d-2}$.
Neither is divisible by $p$. This gives $p\le5\cdot2^{d-3}$,
hence $p\le5\cdot2^{k-6}$. In particular $k\ge8$, since $k<p$
and there is no prime strictly between 7 and 11.

Write $q=k-1-d$ and express the constraints inside the layer as
\[
 Ux=\delta',\qquad U\mathbf1=0,\qquad Ue_i=u_i\in F^q .
\]
Choose a surjection from the zero-sum space to $F^q$ with kernel
the direction of $A$. Define $Ux$ by applying it to
$x-(\sum_i x_i/k)\mathbf1$. The columns
span $F^q$, $\delta'\ne0$, and no nonzero column is parallel to
$\delta'$, by the forbidden lines above.

Let $m$ be the smallest support size of a solution $U\beta=\delta'$
without a sum constraint. We have $m\ge2$. A binary word $x\in A$
and $x-\mathbf1$ give $m\le k/2$. The columns on a minimal support
are independent, since a dependence would let us cancel an entry.
Hence $m\le q$, and each support of size $m$ gives at most one solution.
Fix such a $\beta$ and put $t=(s-\sum_i\beta_i)/k$. The orbit of
$t\mathbf1+\beta$ meets $A$. Subtracting $t\mathbf1$ from each word
in the intersection gives a solution of support size $m$. By
divisibility and the preceding cube bound,
\[
           p\le\min\left\{\binom{k}{m},\,5\cdot2^{k-m-4}\right\}.
\]
For $\theta=m/k\le\alpha$, the binomial theorem gives
$\binom{k}{m}\le \theta^{-m}(1-\theta)^{m-k}=2^{kH_2(\theta)}\le2^{k(1-\alpha)}$.
For $\theta>\alpha$ the second bound is smaller than $2^{k(1-\alpha)}$.
This proves the entropy estimate.

For the first bound it remains to treat $d=k-3$, since otherwise
$p\le5\cdot2^{d-3}$ suffices. Now $q=2$.
Take $\delta'=(1,0)$ and write every nonzero column as
$u_i=b_i(t_i,1)$ with $b_i\ne0$.

For each unordered pair of positions of distinct slopes among these
columns, solve $a u_i+c' u_j=\delta'$. Both offsets are nonzero.
Record the unordered multiset $\{a,c'\}$. The number of occurrences
of each multiset is divisible by $p$. Indeed consider the orbit of
words with baseline $(s-a-c')/k$ and these two offsets. The orbit
lies in the layer. The baseline occurs $k-2>2$ times, so each word
identifies its two exceptional positions. A pair giving this multiset
contributes exactly one word in $A$. If $a\ne c'$, independence of
the columns rules out the swapped assignment. If $a=c'$, there is
only one assignment to begin with. Conversely no parallel pair or
zero column can account for a word. Thus the total number $M_2$ of
different-slope pairs is divisible by $p$ as well.

Suppose there are at most two distinct multisets. Then all columns
at any given slope must coincide. Otherwise take two different
columns of slope $t$. Against each column $u_j$ of another slope,
the offset at $j$ is $1/(b_j(t_j-t))$ in either pairing, but its
partner changes. This puts the offset in both distinct multisets.
They share at most one value, so $b_j(t_j-t)$ is the same nonzero
constant for every off-slope column. Applying $(x,y)\mapsto x-ty$
to $\sum_i u_i=0$ gives a contradiction, since the number of such
columns is positive and less than $p$.

Let $m_t$ count the columns of slope $t$, with $N_0=\sum_t m_t$.
Over the nonzero columns expand
\[
 0=\Big(\sum_i b_i\Big)\Big(\sum_i b_i^{-1}\Big).
\]
Equal slopes contribute $\sum_t m_t^2$. Each different-slope pair
contributes $b_i/b_j+b_j/b_i=-(a/c'+c'/a)$, depending only on its
multiset, so these terms sum to zero by divisibility. It follows
that $N_0^2=\sum_t m_t^2+2M_2=0$ in $F$, impossible since
$0<N_0\le k<p$.

There are therefore at least three distinct multisets, giving
$3p\le M_2\le\binom{k}{2}$. For $k\ge8$ the bound
$k(k-1)/6\le5\cdot2^{k-7}$ follows by checking 8 and comparing
successive ratios. This finishes the proof.
\end{proof}

%% file: finite.tex
\section{The threshold at eleven}\label{sec:finite}

At a few primes we can exclude every nonzero success map, including
maps that might succeed only on entangled input blocks. The key is
a finite-field test on subspaces of the \emph{copy} coordinates.
Its size is independent of the number of sites.

\begin{theorem}\label{thm:finite}
Let $(p,k)$ be $(5,4),(7,6),(11,10)$ or $(13,10)$.
At any fixed $n$, a protocol on at most $k$ copies exact for
$C_\kappa$ on a set of positive Haar measure must have zero success
probability everywhere. The cases $11$ and $13$ use a finite
computation.
\end{theorem}

\noindent
Thus eleven copies are necessary at eleven even for mere positivity.
At thirteen the minimum lies between eleven and thirteen. The
five-level companion \cite[Theorem B]{five} proves a broader
impossibility for arbitrary pure nonstabilizer targets.
Our choice of bases uses the common Pauli directions of
\cite[Lemma 5]{clarke} and \cite{five}.

\subsection{A polynomial test on one set of copy coordinates}
Write $h=p-1$. For $D\subset F^k$ a linear subspace of dimension $d$,
call a symmetric homogeneous polynomial $f$ over $F$ in $k$ variables a
\emph{witness} for $D$ if its degree is $dh$ and
\[
                         \sum_{x\in D} f(x)\ne0\quad\text{in }F.
\]
Every polynomial of degree below $dh$ sums to zero on $D$. Indeed,
use linear coordinates on $D$ and note that a monomial survives
summation only if every exponent is a positive multiple of $h$.
Consequently the sum of a witness is unchanged on every translate.

\begin{lemma}\label{lem:dual}
If $B$ has a witness, then so does its dot-orthogonal complement.
If $B=B'\cap\mathbf1^\perp$ has a witness, then so does $B'$.
\end{lemma}
\begin{proof}
Write $r=\dim B$ and let $u_1,\ldots,u_r$ be a basis.
Split a witness into sums of distinct monomials in permutation
orbits. At least one orbit sum has nonzero sum on $B$.
For a monomial $y^\alpha$ in this orbit, every $\alpha_j\le h$,
since otherwise reduction by $y_j^p=y_j$ would lower the degree
throughout the orbit. For the polynomial
$R(X)=\prod_{i=1}^r(u_i\cdot X)^h$, multinomial expansion gives
\[
 \sum_{y\in B} y^\alpha =
 (-1)^r\frac{\prod_j\alpha_j!}{(h!)^r}\,[X^\alpha]R(X).
\]
Indeed, writing $y=\sum_i t_i u_i$, the left side selects
$\prod_i t_i^h$ with sign $(-1)^r$. The same arrays of exponents
occur on the right, with row and column factorials interchanged.

Now sum $X^{h\mathbf1-\alpha}$ against the indicator
$\prod_i(1-(u_i\cdot X)^h)$ of $B^\perp$ over $F^k$.
Only the term of total degree $kh$ with every exponent $h$ can
survive. The result is $(-1)^{k+r}[X^\alpha]R$.
Sum these identities over the chosen orbit. The factorial
ratio is constant on it, and complementing exponents
maps this orbit bijectively to another. Its orbit sum is the desired
witness on $B^\perp$.

For the second assertion, if $B'\ne B$, multiply a witness for $B$
by $(\sum_j X_j)^h$. On the $p$ cosets indexed by coordinate sum
this multiplies the total sum by $\sum_{t\in F}t^h=-1$.
\end{proof}

\subsection{From one set of coordinates to the whole input}
Let $E=\mathbf1^\perp\subset F^k$. We claim that the following
condition suffices for the impossibility in Theorem~\ref{thm:finite}.
\begin{equation}\label{eq:criterion}
 \text{Every totally dot-isotropic subspace of $E$ has a witness.}
\end{equation}
Here totally isotropic means that all pairwise dot products vanish,
including self-products.

Suppose a nonzero fine success map exists. For fewer than $k$ copies,
tensor with computational bras on unused copies, preserving a nonzero
map and the symmetric-image condition. We will choose a common product
Clifford on the input copies for which the affine support $H'$ of
Section~\ref{sec:orbits} has a nonzero sum against a polynomial
invariant under permutations of the copies. This contradicts orbit
divisibility. Common basis changes of the Choi input legs are allowed,
since they precompose the map by the same transposed Clifford on
each input.

Start with the Choi stabilizer and consider the $k$ digits for the
first site. For each of the $p+1$ Pauli directions $a$ in $F^2$ let
\[
 B'_a=\{u\in F^k:u\otimes a\text{ is a stabilizer label
 supported on these digits}\},\qquad B_a=B'_a\cap E .
\]
Use any nonzero representative of $a$. Distinct directions give
mutually dot-orthogonal subspaces $B_a$ by the symplectic bracket.
From every $B_a$ that is not totally isotropic one can take a
vector of nonzero self-product, by polarization. Such vectors
are independent, so at most $k-1$ directions are excluded.
Choose one of the others and rotate it to the diagonal Pauli.

The projection of the support onto these digits is a translate
of $D_1=(B'_a)^\perp$, since all linear constraints on the projected
support are exactly the diagonal checks supported there. This also
follows from the Lagrangian description in Section~\ref{sec:orbits}.
Condition \eqref{eq:criterion} and Lemma~\ref{lem:dual} give a witness
$f_1$ for $D_1$.

Fix these digits to any supported word. The resulting nonzero
slice is again a stabilizer. Repeat on the next site, obtaining
$D_j,f_j$ for $1\le j\le n$. This selects one fixed list of bases
along one path. No claim of exactness is made for a slice.
Later changes of basis preserve every earlier prefix support
because they are unitary on the remaining systems. In the final
affine support $H'$, for \emph{every} supported prefix of length
$j-1$, the allowed next words form a translate of $D_j$. Indeed
the direction is the projection onto site $j$ of the direction
of $H'$ with its first $j-1$ sites set to zero.

Writing $x^{(j)}$ for the $k$ digits at site $j$, sum from the
last site to the first. Translation invariance of the witness sums
gives
\[
 \sum_{x\in H'} \prod_{j=1}^n f_j(x^{(j)})
     =\prod_{j=1}^n\sum_{y\in D_j}f_j(y)\ne0 .
\]
The left side is zero by Section~\ref{sec:orbits}, proving the claim.

\subsection{Verifying the criterion}\label{sec:search}
Since $k<p$, $E$ is nondegenerate and $r=\dim B\le(k-1)/2$.
At $r=0$ take the constant one. At $r=1$ take the power sum
$S_h(y)=\sum_i y_i^h$, whose value is the Hamming weight on
every nonzero word, between $1$ and $k<p$. More generally, let
$b$ count the independent $r$-subsets of columns of a generator
matrix for $B$. Then
\begin{equation}\label{eq:bases}
                  \sum_{y\in B} S_h(y)^r=(-1)^r r!\,b.
\end{equation}
In the expansion a dependent tuple of columns has fibers of
cardinality divisible by $p$. An independent tuple gives all of
$F^r$ once.

This settles $k=4$. For $p=7,k=6$ only $r=2$ remains.
Every nonzero word has weight at least three by the zero sum and
zero norm constraints. If there are $N$ nonzero columns, at most
$N-3$ lie on any one line. For $N\le4$ we have $1\le b\le6$.
For $N=5$ we have $8\le b\le10$, and for $N=6$ we have
$9\le b\le15$, by counting pairs on different lines.
The only problem would be $b=14$, with a single parallel pair.
A nonzero functional vanishing on this pair gives a word of weight
four. Four nonzero squares in $F_7$ summing to zero must, up to
common square scaling, be $1,1,1,4$ by listing the squares $1,2,4$.
But three signs $\pm1$ and one $\pm2$ cannot sum to zero.

For $p=11,13$ and $k=10$ we verify \eqref{eq:criterion} by finite
enumeration at $r=2,3,4$. The following table gives the counts for
the algorithm below. The last column counts failures to find a
witness. The counts before it include redundant representatives.

\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$p$ & $r$ & Matrices & $p\mid b$ & Minimum verified & Failures\\
\midrule
11&2&1\,041\,118&48\,814&48\,814&0\\
11&3&44\,515\,395&5\,093\,439&2\,808\,577&0\\
11&4&986\,538&105\,107&78\,071&0\\
\addlinespace
13&2&5\,814\,097&253\,405&253\,405&0\\
13&3&307\,164\,839&12\,015\,403&9\,004\,498&0\\
13&4&5\,064\,972&458\,322&236\,638&0\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Representatives.}
Permuting columns preserves the test. Generate systematic matrices
$[I_r\mid A]$ whose rows sum to zero and satisfy $AA^t=-I_r$.
The following filters keep at least one representative of every
space, up to permutations.

Choose a minimum-weight first word $a$, normalized so its sorted
entries are lexicographically least among its nonzero scalar
multiples, using residues $0,\ldots,p-1$. It contains a $1$.
The coordinates vanishing on $a$ have rank $r-1$ as functionals on
$B$. Otherwise an independent word supported on the same positions as
$a$ would let us cancel an entry. Thus $a$ can be the first
systematic row. Among systematic forms with this first-row
multiset, choose a lexicographically least tail $A$, read row by row.
\begin{enumerate}
\item The columns of $A$ are lexicographically ordered, as are
its rows after the first. Otherwise permute tail columns or swap
two later rows together with their pivot columns.
\item Reject a newly added row of smaller weight than $a$.
For the second full row $b_2$ check also every $b_2-ta$, $t\in F$.
None can vanish since the two pivot columns make the rows independent.
\end{enumerate}

\paragraph{Reproduction.}
Enumerate sorted first tails and append all permitted rows, applying
these filters to each available prefix. With $d$ rows chosen,
solve for a tail with sum $-1$ orthogonal to the earlier tails.
These linear conditions have rank $d+1$ since the earlier tails
have Gram matrix $-I_d$ and the all-ones tail has orthogonal
residual of norm $k-r+d\ne0$. Loop over all but one of the free
variables and solve the remaining quadratic for norm $-1$, including
linear and constant cases. This gives the counts in the Matrices column.

Discard matrices with $p\nmid b$ by \eqref{eq:bases}. Test that
$a$ really has minimum weight by ranging over all projective words
in $B$. For every remaining matrix, try the polynomials
\[
          \prod_{d\in\lambda} S_d(y),\qquad S_d(y)=\sum_i y_i^d,
       \qquad \lambda\vdash rh,\quad 3\le d\le h .
\]
List the parts in decreasing order with repetitions, and try
partitions in descending lexicographic order. Use one word per
projective point and sum the values modulo $p$. The omitted
factor $p-1$ is a unit. Stop at the first nonzero sum. In every
case one of the first seven partitions suffices. The accompanying
\texttt{checks/obstruction.cpp} implements these loops. This completes
the computer-assisted proof of Theorem~\ref{thm:finite}.
\hfill$\square$

%% file: haar.tex
\section{Haar success at and below the copy threshold}\label{sec:haar}

\subsection{The scale at \texorpdfstring{$p$}{p} copies}\label{sec:scale}
For one sector, the two triangle inequalities in \eqref{eq:tangent}
give, uniformly in $n$,
\begin{equation}\label{eq:slopeprob}
 Q_n(\psi)=\frac{p}{B}\,\delta+O_p(\delta^{3/2})
                      \qquad(\delta\to0).
\end{equation}
On Haar-random blocks, with probability tending to one as $n$ grows,
$Q_n<1/B$ at five and $Q_n>1/B$ at every larger prime.

\begin{theorem}\label{thm:bias}
Let $M=p^n$ and take $\psi$ Haar-random. For the single sector
$Q_n$ of \eqref{eq:effect},
\begin{equation}\label{eq:typical}
 \begin{aligned}
 |\mathbb E Q_n-1/B|&\le p!\,M^{-2},\\
 \mathbb E[(Q_n-1/B)^2]&\le (2p)!\,M^{-4},\\
 \operatorname{Var} Q_n&\le (2p)!\,M^{-5}.
 \end{aligned}
\end{equation}
For fixed $p$ as $n\to\infty$,
\begin{equation}\label{eq:bias}
 M^2(BQ_n-1)\ \longrightarrow\
 \begin{cases}
 -11 & p=5,\\
 p-1 & p\ge7
 \end{cases}
 \qquad\text{in mean square}.
\end{equation}
\end{theorem}

\begin{proof}
We extend the trace and crossing argument of the five-level
companion \cite[Yield on a Haar-random block]{five}, which gives the
exact pooled mean and matching variance order at five.
Put $X=Q_n-1/B$, removing the identity tuple from \eqref{eq:effect}.
Write $D_s=M(M+1)\cdots(M+s-1)$. The Haar mean of
$(|\psi\rangle\langle\psi|)^{\otimes s}$ is the normalized symmetric
projector $\sum_{P\in S_s}U_P/D_s$, by unitary invariance.
For $X$ and $X^2$ we use $s=p,2p$ respectively, with copy matrix
$R=G$ or $G\oplus H$ for nonidentity $G,H$ from \eqref{eq:effect}.
Indexing the permutations by their inverses, the trace is
\[
 \tr(U_R U_{P^{-1}})=M^{s-\operatorname{rank}(R-P)} .
\]
Indeed the trace counts fixed words, with the same linear constraint
on each of the $n$ sites. The absolute coefficients from the
nonidentity tuples sum to at most one before summing over permutations.

\paragraph{A rank bound on part of a block.}
Write $u=(i)_{i\in F}$ and $u^2=(i^2)_{i\in F}$. For the first
nonzero index $j$ of $\lambda$, $G-I$ is $N^j$ times an invertible
polynomial in $N$. Its kernel consists of the polynomials of degree $<j$
and its image consists of all polynomials of degree at most $p-1-j$.
Every vector in the kernel has zero sum and zero dot product with
$u$, since $j\le p-2$ and $\sum_i i^d=0$ for $0\le d<p-1$.
Both $G$ and $G^t$ fix $\mathbf1,u,u^2$.

For $|S|>(p-1)/2$ and distinct $a_i\in F$ indexed by $i\in S$,
the columns $w_i=Ge_i-e_{a_i}$ span at least two dimensions.
They are nonzero by Section~\ref{sec:prob}. Their dot products with
$u,u^2$ are $i-a_i,i^2-a_i^2$. If all $a_i=i$, any two columns
are independent, since $e_i-\alpha e_l$ for $i\ne l$ cannot have
both zero sum and zero first moment. Otherwise, collinearity forces
all $i-a_i\ne0$ and all $i+a_i$ equal. This reflection has one fixed
point, excluded from $S$, so $S$ contains both members of some
reflected pair. Their columns would be negatives by their first
moments. The sum of the two coordinate vectors would then belong
to the kernel of $G-I$, despite having sum two.

\paragraph{Permutations between blocks.}
If $P$ preserves the two blocks, the rank of $G\oplus H-P$ is at
least four. Suppose it sends $l\ge1$ indices each way between blocks.
The rank is then at least five, as follows.
\begin{itemize}
\item For $l=1,2$, the columns staying in their blocks have rank
at least two in each. Their block sums vanish, whereas a crossing
column has block sums $1,-1$ up to order.
\item For $l\ge3$, project onto the first block. The image contains
$l$ coordinate axes from the second block. Columns staying in the
second block lie in the kernel of this projection. For $l=p$ the
image suffices. For $4\le l<p$ one such kernel column suffices.
For $l=3$ and $p\ge7$ there are at least two independent ones.
\item For $l=3$ and $p=5$, every entry of $G$ is nonzero since
$G_{ij}=\mathbf1_{i=j}+\lambda_3(i-j)$. A column staying in the
first block retains at least four nonzero entries, adding a dimension
to the three axes. A column staying in the second adds one more.
\end{itemize}

Since $D_s\ge M^s$, summing over the $s!$ permutations gives the
first two bounds in \eqref{eq:typical}. For the variance, the
block-preserving terms in $\mathbb E X^2$ factor exactly as
\[
               \frac{D_p^2}{D_{2p}}(\mathbb E X)^2
               \le (\mathbb E X)^2 .
\]
Here $X$ is real even though the individual coefficients are complex.
Subtracting the squared mean leaves at most the absolute bound on
the crossing terms, $(2p)!\,M^{-5}$.

\paragraph{Leading term of the mean.}
Let $b_a$ count pairs $(\lambda,P)$ with $\lambda\ne0$,
$\lambda_3=a$, $P\in S_p$ and $\operatorname{rank}(G_\lambda-P)=2$.
Since $D_p/M^p=1+O_p(M^{-1})$, the trace formula gives
\[
 M^2(B\mathbb E Q_n-1)=\sum_{a\in F} b_a\omega^{ac/2}+O_p(M^{-1}).
\]
We prove in Section~\ref{sec:ranktwo} that at five $b_0=0$ and
$b_a=11$ for $a\ne0$. For $p\ge7$ only $b_0=p-1$ is nonzero.
Since $c\ne0$, the character sums to $-1$ over $F^\times$,
giving $-11$ at five.
The variance of $M^2(BQ_n-1)$ is $O_p(M^{-1})$, proving
\eqref{eq:bias}. Both limits are nonzero, so the asserted signs
hold with probability tending to one.
\end{proof}

\subsection{Counting the rank-two terms}\label{sec:ranktwo}
We give a hand count for every prime. Appendix~\ref{sec:verification}
checks five and seven separately.

Fix $G=G_\lambda\ne I$ with first nonzero index $j$ as above.
Write $Pe_i=e_{\sigma(i)}$ and assume $D=G-P$ has rank two.
For $P=I$ this means $j=p-2$, giving $p-1$ choices of $\lambda$.
Now take $P\ne I$. There is at most one fixed point of $\sigma$. Indeed
the columns of $D$ at two fixed points would be independent by the
kernel argument above, forcing every column to have zero first moment.

Consider the map on $\im D$ given by dot products with $u,u^2$.
Its values on the columns are
\[
              (i-\sigma(i))\big(1,\,i+\sigma(i)\big).
\]
If the map has rank one, all moved points follow a single reflection
$i\mapsto b-i$. Its central point must be fixed, so this is the
whole permutation. Now $PNP=-N$ and $PGP=G^{-1}$. Thus $PG$ is an
involution, triangular in the monomial basis with diagonal $(-1)^d$
in degree $d$. Its negative eigenspace has dimension $(p-1)/2$,
which equals the rank of $G-P$. This gives exactly five reflections
per nonzero tuple at five and none at larger primes.

Otherwise the moment map is injective on $\im D$. Both moments
vanish on $\im(G-I)$, so these images intersect trivially. From
$P-I=(G-I)-D$ we obtain
\[
 \ker(P-I)\subseteq\ker(G-I),\qquad
 (P-I)x\in\im(G-I)\ \Longrightarrow\ (P-I)x=(G-I)x .
\]
Each cycle indicator of $P$ therefore has sum zero, forcing a single
$p$-cycle. Then $p-1\le(p-j)+2$ by the rank inequality, so $j=3$.
Choose $y$ with $Py=y+\mathbf1$ by numbering the cycle. Its values
are a permutation of $F$. Since $\mathbf1\in\im(G-I)$,
$(G-I)y=\mathbf1$. The leading operator $\lambda_3N^3$ in $G-I$
lowers any degree at least three by exactly three.
Thus $y$ is a cubic with leading coefficient $a$ satisfying
$6\lambda_3a=1$.

If $p\ge7$, the pointwise square $y^2$ has degree six, and
$(P-I)y^2=2y+\mathbf1$ belongs to $\im(G-I)$ since $3\le p-4$.
Hence $(G-I)y^2=2y+\mathbf1$. Comparing cubic coefficients gives
$120\lambda_3a^2=2a$, contradicting $6\lambda_3a=1$ since $p\nmid108$.
This also covers the endpoint $p=7$, where the square has degree $p-1$.

At five write $y(i)=a(i-b)^3+e(i-b)+f$. The sum of its squares is
zero because $y$ permutes $F$. Only the fourth power of $i-b$
survives summation, giving $0=-2ae$ and hence $e=0$.
Conversely, for fixed $a$ as above, each $b$ gives a permutation
polynomial since cubing is bijective. It determines a unique cycle
by $y(\sigma(i))=y(i)-1$. Changing $f$ has no effect and distinct
$b$ give distinct cycles, since two numberings of the same cycle
differ by a constant. For each such cycle $G-P$ kills $\mathbf1,y$
since $Gy=Py=y+\mathbf1$, so its rank is at most three. It is even.
Indeed $G$ is unipotent and $(P-I)^5=P^5-I=0$. Both are orthogonal,
so their Cayley transforms $(R-I)(R+I)^{-1}$ are skew-symmetric.
Their difference is
$2(G+I)^{-1}(G-P)(P+I)^{-1}$, of even rank. The lower bound two
now gives equality. Counting the identity, five reflections and
five cycles gives eleven per nonzero $\lambda_3$, as claimed.

\paragraph{Pooling sectors.}
At a two-dimensional stop we may accept any $c'=m_3(v)$ with
$c'/6\in\kappa(F^\times)^3$. Use $t=sr$ with $c's^3=6\kappa$
to give coefficient $\kappa$ in the new coordinate $r$.
For the copy permutation $(R_s f)(i)=f(si)$ we have $NR_s=sR_sN$,
so $m_j(R_sv)=s^j m_j(v)$. By the cell description,
$U_{R_s}P_c U_{R_s}^*=P_{s^3c}$. Identical powers are fixed by
$U_{R_s}$, hence these sectors have equal probability.
Pooling multiplies $Q_n$, its linear coefficient and its limiting
Haar mean by $|(F^\times)^3|$. At five the pooled probability is
$4Q_n$, so \eqref{eq:bias} recovers the companion's limit
$M^2(4/5-4Q_n)\to44/5$ in mean square.

\subsection{A bound for exact and approximate outputs}

The local obstruction \eqref{eq:quadratic} uses inputs near a
stabilizer. We now allow a fixed positive distance from all
stabilizers. We adapt the prediction argument behind the qubit Haar
obstruction in \cite[Theorem 2, Lemma 4 and \S5, pp.~4--7]{eight}.
The prime-to-$p$ order of each copy permutation lets us control
the growth of its cyclic span. Averaging squared overlaps avoids
selecting a single large overlap at each success leaf.

\begin{theorem}\label{thm:haar}
Let $1\le k<p$, $M=p^n$, and
$L_k=k!-1+(\sqrt p-1)\binom k2$. For any stabilizer protocol
on $k$ identical copies, let $\eta_\psi$ be its unnormalized
success output on one site and $P(\psi)=\tr\eta_\psi$.
Fix a pure nonstabilizer $\phi$ on that site and write
$f=F_{\rm stab}(\phi)$. For Haar-random pure input blocks,
\begin{align}
 \mathbb E P(\psi)&\le \frac{L_k^2}{2(\sqrt p-1)M}
           &&\text{if exact for $\phi$},\label{eq:exacthaar}\\
 \mathbb E\big[\langle\phi,\eta_\psi\phi\rangle-f P(\psi)\big]
 &\le \frac{1-2f+pf^2}{4(pf-1)}\frac{L_k^2}{M}
           &&\text{without exactness}.\label{eq:robust}
\end{align}
In particular, on the promise $\delta\ge b$ for any fixed
$0<b<1$, no positive success floor uniform in $n$ is possible
even if one asks only for conditional squared fidelity at least
$f+\epsilon$ with a fixed $\epsilon>0$.
\end{theorem}

\begin{proof}
Work at a fixed seed in a truncated tree as in
Section~\ref{sec:orbits}. The bounds are uniform. For
\eqref{eq:robust} pass to the limit on its two nonnegative
terms separately. Put $m=kn$ and compare the maximally mixed
input $I/p^m$ with the Haar average
\[
  \Omega=\frac1{D}\sum_{g\in S_k}U_g,\qquad
  D=M(M+1)\cdots(M+k-1).
\]
This is the same Haar formula as in Section~\ref{sec:scale}.

\paragraph{The branch description.}
At any node with nonzero map $K$ in the refined tree, $K$ is a scalar
multiple of a Clifford isometry between stabilizer codes, zero off
its input code. Its effect is $K^*K=\lambda P_H$ for $\lambda>0$,
where the input code projector $P_H$ uses an isotropic space $H$ of
Weyl labels and a linear eigencharacter $\sigma$ on $H$.
Under the maximally mixed law the node has probability
$\lambda p^{-\dim H}$.

For the prime-dimensional normal form see \cite[Theorem 4]{hhg}.
We keep track of the history because predictions must precede the
outcomes. Appending stabilizers and applying Cliffords
have the asserted form. A measurement commuting with the current
output stabilizers reads a logical Pauli or is determined. In the
former case, decoding the two codes pulls the observable back to a
fresh input label $x$, so $H$ grows by that label. Conditional on
this history, $\sigma(x)$ is uniform for the maximally mixed law,
since the $p$ subcodes have equal ranks. A measurement not commuting
with the output stabilizers leaves the input code unchanged. Choose
one noncommuting stabilizer generator and carry the pair, after
rescaling, to $Z,X$ on one qudit. Clear the other generators on
this pair by generator changes. The measurement takes a fixed
computational state to a Fourier state times a scalar of modulus
$p^{-1/2}$ and leaves the logical factors untouched. This proves
the induction, including discards refined to measurements.

\paragraph{Overlaps at a leaf.}
After discards are refined, a nonzero output code is either
a stabilizer ray or the full qudit. In the latter case
$\dim H=m-1$, $KK^*=\lambda I$ and
\[
 B_g=\lambda^{-1}KU_gK^*,\qquad
 Y=\sum_g B_g=I+\sum_{g\ne I}B_g.
\]
The leaf contributes $\lambda Y/D$ to the mean success output.
Dividing by its maximally mixed probability $\lambda p^{1-m}$
gives $p^mY/(pD)$ with $p^m/D\le1$.

Let $h_g=\dim(H+gH)-\dim H$. The Hilbert--Schmidt norm satisfies
\begin{equation}\label{eq:overlap}
 \|B_g\|_{\rm HS}^2=\tr(P_H U_gP_H U_g^*)
                    =\chi_g p^{1-h_g},
\end{equation}
where $\chi_g$ is one if $\sigma(gu)=\sigma(u)$ whenever
$u,gu\in H$, and zero otherwise. Indeed, expand the two
projectors in Weyls. Only the intersection of $H$ and $gH$
contributes and the resulting character sum vanishes unless
the characters agree there.

\paragraph{Forced outcomes.}
Fix $g\ne I$ in advance and follow the steps adding a label $x$.
Write $H$ for the current space just before the step and
$h=\dim(H+gH)-\dim H$ for its excess.
Count a growth step if $x,gx$ are independent modulo $H+gH$.
Count a prediction step if there is a relation
\[
 \alpha x+\beta gx=z+gw,\qquad z,w\in H,\qquad \alpha+\beta\ne0 .
\]
Decide whether to predict and choose a witnessing relation before
seeing the fresh outcome.
On a leaf with $\chi_g=1$, the identity
$g(\beta x-w)=z-\alpha x$ forces
$(\alpha+\beta)\sigma(x)=\sigma(z)+\sigma(w)$.
Thus a prediction step must guess a fresh uniform symbol correctly.
Let $N_g,N_f,N_-$ count growth steps, predictions and decreases
of the current excess $h$, respectively. Growth increases $h$ by
one. A decrease occurs when $x,gx\in H+gH$, is by one and is a
prediction. Thus $h_g=N_g-N_-$ at the leaf.

Let $q$ be the order of $g$ and
$T=I-q^{-1}\sum_{j=0}^{q-1} g^j$. This is defined since $k<p$.
On copy coordinates $T$ is a self-adjoint projection onto
$\operatorname{im}(g-I)$ of rank $r\ge1$. Extend it to labels as
before. Write $A(H)=\sum_j g^j H$. At a step with neither growth nor prediction a
dependence exists and its coefficient sum must be zero. Thus
$(g-I)x\in H+gH$ and, by telescoping, $Tx\in A(H)$. Since $T^2=T$
and $A(H)$ is invariant, this step adds nothing to $T A(H)$.
A decrease step also adds nothing, since already $x\in H+gH$.
Each remaining step adds at most $r$ dimensions. Indeed the new span
comes from the single orbit $g^jTx$, and the characteristic
polynomial of $g$ on the $r$-dimensional copy space $\im T$
annihilates $g$ there even after tensoring with the label space.

The kernel of $T$ on labels is symplectically nondegenerate of
dimension $2n(k-r)$ because the projection on copy coordinates
is self-adjoint. Therefore $\dim(H\cap\ker T)\le n(k-r)$ and at a full-output leaf
\[
 nr-1\le\dim TH\le\dim T A(H)
     \le r(N_g+N_f-N_-)=r(h_g+N_f).
\]
In particular $h_g+N_f\ge n-\mathbf1_{\{r=1\}}$ by integrality.
Rank $r=1$ occurs exactly for transpositions.

\paragraph{Averaging over the tree.}
For the fixed $g$, under the maximally mixed law the process
$p^{N_f}\mathbf1_{\{\text{all predictions so far correct}\}}$
is a martingale starting at one. Indeed a prediction, chosen
before the fresh reading, is correct with conditional probability
$1/p$. Stop the process at the leaves. Make $B_g$ zero outside
the full-output success leaves. The preceding inequality and
\eqref{eq:overlap} imply
\[
 \mathbb E_{\rm mix}\|B_g\|_{\rm HS}^2\le
 p^{1-n+\mathbf1_{\{r=1\}}},\qquad
 \mathbb E_{\rm mix}\left\|\sum_{g\ne I}B_g\right\|_{\rm HS}^2
     \le p L_k^2/M .
\]
The second estimate is the triangle inequality in the space of
square-integrable matrices. It includes $k=1$, when the sum is empty.

\paragraph{Converting overlap into success.}
In the exact case a rank-one code leaf contributes zero.
On a full-output success leaf $Y=s|\phi\rangle\langle\phi|$
for some $s\ge0$, so
\[
    \|Y-I\|_{\rm HS}^2=s^2-2s+p\ge2(\sqrt p-1)s.
\]
The Haar probability at that leaf is at most its mixed
probability times $s/p$. Averaging proves \eqref{eq:exacthaar}.

In general take $A=|\phi\rangle\langle\phi|-fI$.
A rank-one code contributes nonpositively to the expectation
of this observable. We have $z=pf-1>0$, since a pure state
cannot have uniform probabilities in every Pauli basis by
Weyl orthogonality. On a full-output leaf,
\[
 \tr(AY)\le -z+\|A\|_{\rm HS}\|Y-I\|_{\rm HS}
       \le\frac{\|A\|_{\rm HS}^2}{4z}\|Y-I\|_{\rm HS}^2 .
\]
Using the positive upper bound and $\|A\|_{\rm HS}^2=1-2f+pf^2$
gives \eqref{eq:robust}.

Finally, the Haar probability of $\delta<b$ is at most
$p^{2n^2+n} b^{M-1}$ by counting lists of $n$ signed generators
and using the one-coordinate Haar tail. This tends to zero.
On the promised set a fixed fidelity margin and a positive
success floor would give a fixed positive lower bound on the
integrand in \eqref{eq:robust}. Off the set it is at least $-1$.
This contradicts \eqref{eq:robust} as $n$ grows.
\end{proof}

%% file: constant.tex
\section{An explicit success constant}\label{sec:constant}

The one-site compactness argument and the inverse estimate can
both be made quantitative. We give a closed value to specify the
dependence on $p$. The bound is too small for estimating the
number of repetitions in an experiment.

\paragraph{One site.}
Let $B=p^{(p-3)/2}$ and set
\[
\begin{aligned}
 t&=\frac1{8B(p-1)}, &\beta&=2^{-p}pt/4, &d&=2p,\\
 H&=B(4p)^p+(d+1)^2, &L&=(d^2+d)/2, &R&=(d+1)^d,\\
 W_0&=\big(1+H(dH)^L\big)^{2(p-1)R}.
\end{aligned}
\]
We claim that $c_1=\beta/(BW_0)$ works in \eqref{eq:lines}.
For $\delta\le t$, \eqref{eq:tangent} gives
$Q_1\ge p\delta/(4B)$. Indeed, dividing the right side by
$\sqrt{p\delta/B}$ for $\delta>0$ leaves at least
$1-(p-1)t/2-\sqrt{B(p-1)t/2}\ge1/2$.

Extend $Q_1$ to a homogeneous polynomial on $d$ real coordinates
$X$ by using the unnormalized vector in the projector expectation.
Put
\[
             J(X)=B Q_1(X)+(\|X\|^2-1)^2 .
\]
Its coefficients belong to $\mathbb Z[i,\omega]$. The sum of their
absolute values under any embedding is at most $H$, since
\eqref{eq:effect} gives $Bp^p$ products of $2p$ linear forms,
each of coefficient norm two, before adding the last square.
On the compact set
\[
     1/2\le\|X\|^2\le3/2,\qquad
     1-F_{\rm stab}(X/\|X\|)\ge t
\]
the polynomial is positive by the one-site zero set. Its boundary
values are at least $\beta$, by the small-$\delta$ estimate and
homogeneity at the infidelity boundary, and the added square
at the two radii. If this set is empty there is nothing to prove.

Suppose its minimum $m$ is less than $\beta$. Minimize
$J+s\sum_i X_i^{d+2}$ on the same set as $s\downarrow0$.
Uniform convergence gives interior minimizers $X_s$ for all
small $s>0$, with $J(X_s)\to m$. At these points
\[
         X_i^{d+1}=-T\partial_i J,\qquad T=1/((d+2)s).
\]
For each of the $R$ monomials $X^a$ with every $a_i\le d$, expand
$JX^a$ and replace excessive powers using this rule, taking the
least eligible index each time. Total degree starts at most
$d^2+d$ and falls by at least two per replacement along any
expansion path. Thus the resulting matrix $M(T)$ of coefficients
in those monomials has row sums of coefficient norms at most
$H(dH)^L$, counting powers of $T$ as well. This bound holds in
every embedding. At $X_s$ the vector of monomial values is nonzero
(it includes $1$) and is an eigenvector with eigenvalue $J(X_s)$.
No uniqueness of polynomial remainders is needed.

The coefficient of the highest power of $T$ in
$\det(YI-M(T))$ is a nonzero polynomial $P(Y)$. Dividing by that
power and passing to the limit gives $P(m)=0$.
The product of its conjugates over the embeddings of
$\mathbb Q(i,\omega)$ is a nonzero integer polynomial of coefficient
norm at most $W_0$. Indeed the determinant expansion is bounded
by the product of the row norms, and there are at most $2(p-1)$
embeddings. After removing powers of $Y$ the constant term has
modulus at least one. Hence a nonzero root of modulus at most one
has modulus at least $1/W_0$. Thus $m\ge\min\{\beta,1/W_0\}$ in
all cases. Restricting to unit vectors proves the claim.

\paragraph{All sites.}
With the small-moment threshold in \eqref{eq:small}, put
\[
\begin{aligned}
 \gamma&=[2(B-1)]^{-2}, &\tau&=\gamma^3/8, &
 \rho&=\gamma^3\tau^3/4,\\
 \epsilon&=\rho^3/256, &a&=\rho/4, &C&=4/(\rho^5\epsilon^2),\\
 R_0&=p^{\lceil(C/a)^4\rceil}C/\tau, & b&=\tau a\gamma/2 .
\end{aligned}
\]
If $\mu\ge\gamma$, the level set $S$ in Section~\ref{sec:prob}
has size $\gamma M/2\le s\le M/\tau$, since
$\sum f^2\le s+\tau M$. Its energy is at least $2\rho s^3$.
In Lemma~\ref{lem:additive}, $|A|\ge as$ and each difference
has at least $\rho\epsilon^2 s^3/4$ walks, giving $|A-A|\le Cs$.
Thus $K\le C/a$, $|V_0|\le R_0 M$, and the $f$-mass of $V_0$
is at least $bM$. The rank argument gives $p^r\le R_0/b$,
hence $F_*\ge b^2/R_0$. Combining \eqref{eq:lines} and
\eqref{eq:small}, a valid choice in Theorem~\ref{thm:main} is
\[
                c_p=\min\big\{1/(2B),\ c_1(b^2/R_0)^{p-1}\big\}.
\]
In particular one may take $c_p\ge p^{-p^{O(p)}}$.
Indeed $H,R$ and the reciprocals of $\gamma,\tau,\rho,\epsilon,a,b$
are all at most $p^{O(p)}$, as is $C$, so $\log_p W_0$ and
$\log_p R_0$ have the same upper bound.